\documentclass[11pt]{amsart}
\usepackage[hmargin=1.12in,vmargin=1.06in]{geometry}
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+latxfont.map}
\usepackage{amsmath,amssymb,amsthm,mathtools,hyperref,booktabs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\mass}{\mathcal M}
\title[Computational universality of tensor ill-posedness]{Computational Universality of Tensor Ill-Posedness and Certified Approximation}
\author{Jonathan Alter}
\date{December 30, 2026}
\hypersetup{hidelinks,pdftitle={Computational Universality of Tensor Ill-Posedness and Certified Approximation},pdfauthor={Jonathan Alter},pdfsubject={Tensor approximation, attainment, arithmetic and computational complexity}}
\begin{document}
\begin{abstract}
We construct rational three-way tensors for which the value, attainment and explicit representation of optimal low-rank approximations are computationally distinct. At the certified common border rank of a distinguished incidence core and throughout fixed proportional rank surplus, independent Boolean predicates control real and complex attainment and hard versus cheap literal output. Positive exact algebraic errors admit deterministic polynomial-time relative-precision evaluation and comparison with explicitly encoded real algebraic thresholds despite exponential exact-description and output resources. A second construction has positive exact polynomial-bit rational prices in both fields at every allowed budget, with independent attainment and sharp $2^{\Theta(r^2)}$ literal array and factor-list complexity at fixed relative accuracy. Rational real test encodings give distributed significand hardness and doubly exponential individual-term cancellation, including deterministic separate-exponent array and first-factor density over both fields throughout any fixed proportional surplus, robust to retaining arbitrary halves of all three modes. Intrinsic bounds cover common-field height, independent numerical error directions and shared-parameter polynomial descriptions; sharp instability laws persist under adaptive last-factor repair. We also characterize unknown-optimum attainment by exact polynomial-infimum comparison and give uncapped output-sensitive search reductions. The results distinguish ordinary explicit output from compressed encodings and price evaluation, at each stated actual fitting budget.
\end{abstract}
\maketitle
\par\smallskip
\noindent{\small\textbf{AI assistance.} This research was directed by Jonathan Alter and developed with substantial assistance from ChatGPT 6.3 Astra and other AI research agents in conjecture generation, proof development, mathematical checking, literature exploration, and manuscript preparation. No independent human verification of the proofs is claimed.}
\par\smallskip

\section{Introduction and main theorem}
The best low-rank approximation of a matrix is governed by its singular values and always exists. For higher-order tensors, the infimum may fail to be attained, and even an approximation to an attained optimum may be difficult to write down. We ask a more refined question: can the existence of an optimizer, the size of its representation, and the computational cost of evaluating the optimum be controlled independently? The constructions below make this distinction quantitative at the certified starting rank of a distinguished subarray and with a fixed proportional rank surplus.

For a three-way tensor $T$ and a length budget $j$ write
\[
 E_j^F(T)=\inf\left\{\|T-X\|_F^2:
 X=\sum_{a=1}^j u_a\otimes v_a\otimes w_a,\quad u_a,v_a,w_a\text{ over }F\right\}.
\]
The subscript $F$ on the norm denotes Frobenius norm, not the scalar field. When the target is fixed, $E_{j,F}$ and $E_j^F(T)$ denote the same squared infimum. We use $F=\R,\C$ for Euclidean claims; for any embedded field $K\subseteq\C$ the norm is the one in its archimedean embedding. Define the mass of an actual list by
\[
 \mass=\sum_{a=1}^j\|u_a\|\|v_a\|\|w_a\|.
\]
Mass is unchanged by rescaling a simple term’s factors inversely. The formal Laurent-order invariants are treated in the technical supplement and are not needed as notation in the present article.

We distinguish the following resources.
\begin{itemize}
\item \emph{Attainment} is existence of a list at the infimum; a uniquely specified point of the rank closure need not have rank at most $j$.
\item \emph{Literal output} means explicit binary numerators and denominators, with real and imaginary parts printed separately for Gaussian rational data. We distinguish the factor list itself from the complete reconstructed array: a large mass alone does not force long array entries. Our main numerical lower bound holds even for the reconstructed array, not merely for the factors.
\item \emph{Exact algebraic resources} mean field of coefficients or absolute logarithmic Weil height, and require separate estimates.
\item \emph{Output-sensitive search} asks for error certificates and recovery from every admissible literal output, with running time measured also in the printed output size.
\end{itemize}

\paragraph{Main result.} Theorems~\ref{thm:unified-independent}, \ref{thm:designed-start} and Corollary~\ref{cor:preserve-actual-source} bring the three distinctions together: independently programmable real and complex attainment and hard versus cheap literal reconstructed arrays, at a certified common true border rank of the distinguished slice core and fixed proportional surplus. Its positive exact loss table is supplied by a finite polynomial-length algebraic descriptor. Theorem~\ref{thm:complete-evaluator} strengthens this construction on a fixed rational family by giving an efficient numerical evaluator and exact real-algebraic-threshold comparisons; no comparable algorithm for arbitrary tensors is claimed. Sections~\ref{sec:unknown-comparison} and \ref{sec:uncapped-relative-search} complete the broader computational perspective: the first characterizes the decision of attainment when the optimum is unknown, and the second addresses the search cost of returning an actual reconstructed array. They are not hypotheses of Theorem~\ref{thm:complete-evaluator}; taken together the three results distinguish the decision, value and production problems.

\paragraph{Rational-price capstone.} Theorem~\ref{thm:rational-capstone} proves a stronger joint output-and-price theorem on a second explicit source: the exact positive price itself is a short rational while the literal array and factor-list costs have the sharp quadratic rank exponent. Corollary~\ref{cor:rational-density} supplies distributed precisions and large individual cancellation; Theorem~\ref{thm:full-deterministic-split} gives deterministic separate-exponent density on arbitrary actual nearfits throughout any fixed positive proportional surplus. Corollary~\ref{cor:adaptive-repair} gives sharp adaptive repair probabilities and polynomial-description lower bounds on the same encoding. The rational-price family is distinct from the original evaluator source.\par

Ordinary tensor rank and many related optimization problems are computationally hard \cite{hastad,hillar,shitov,ss}. Best low-rank approximation may fail to attain its infimum \cite{desilva}. The contribution here is not the existence of either phenomenon separately. It is the simultaneous control of attainment, scalar error evaluation, and literal representation of low-rank approximants. The original-length requirement is important: a larger bicriteria length in a relative approximation algorithm can change the problem \cite{swz}. We distinguish unconditional encoding-size lower bounds from time lower bounds conditional on computational complexity hypotheses.

The tolerant arithmetic machinery uses bounded ETR-INV, introduced by Abrahamsen, Adamaszek and Miltzow~\cite{aam}, and the gap and assignment-tester inputs of Stade~\cite[Theorem 2 and Sections 4--7]{stade}, whose graph-powering approach builds on Dinur~\cite{dinur}. The capstone evaluator and the uncapped output-sensitive search construction are presented through the actual calibrated incidence source. The companion graph-based certified-compression reduction is not included here. Long common calibration and incidence proofs, exact gate programs, and certified graph-recovery constructions are collected in \cite{proofcollection}. References to parts of this collection identify proof dependencies, not external claims of priority. We give the spectral optimum wrappers, the scalar and rank mechanisms of the unified construction, and the numerical resource reduction. Supporting proofs of the basic arithmetic constructions are indexed in the supplement.

\par\medskip
\subsection*{Guide to the main results}
\noindent We give the common physical proof architecture once, then prove the distinct field, output and value properties on the same family.
\begin{center}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.64\linewidth}@{}}
\toprule
Question & Location and proof role \\
\midrule
Unified construction & Theorem~\ref{thm:complete-evaluator}: independent attainment and literal-output control, true common core border rank, fixed proportional surplus and efficient value evaluation. \\[2pt]
Geometry and output & Section~\ref{sec:positive}: original rank recovery, tolerant arithmetic and literal array lower bound. \\[2pt]
Independent switches & Theorems~\ref{thm:unified-independent}, \ref{thm:designed-start}: exact affine budget laws and physical marker construction. \\[2pt]
Evaluation and representation & Section~\ref{sec:capstone-evaluator}: dense precision bank, strict floor, exact comparison and matching gap. \\[2pt]
Companion complexity & Sections~\ref{sec:unknown-comparison}--\ref{sec:uncapped-relative-search}: exact unknown-optimum attainment and uncapped output-sensitive search. \\[2pt]
Rational-price capstone & Section~\ref{sec:rational-capstone}: exact rational prices with sharp quadratic-exponent output, deterministic independent-exponent precision, adaptive repair and nonlinear-description bounds at any fixed surplus. \\
\bottomrule
\end{tabular}
\end{center}
\par\medskip
\noindent{\setlength{\fboxsep}{8pt}\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\textbf{Joint rational-price and sharp-output universality (Theorem~\ref{thm:rational-capstone}).}
On a separate polynomial-bit rational construction, a distinguished actual subarray has common true border rank $r$ and, throughout any fixed positive proportional surplus, both exact squared optimal errors are short positive rationals; the real and complex attainment decisions are independent, and at every fixed relative loss factor the hard literal array and factor-list costs are $2^{\Theta(r^2)}$. The cheap branch has polynomial-cost output. No constraint on fitting variables or assertion of border rank $r$ for the full positive-error target is used. Theorem~\ref{thm:full-deterministic-split} makes separate-exponent array precision deterministic for all nearfits at arbitrary fixed surplus, even on arbitrary half-retained mode sets.
\end{minipage}}}
\par\medskip
\subsection*{Two constructions and their proof volumes}
The two constructions have distinct error-value laws. Their rank-surplus constants are not identified: $\delta$ belongs to the original evaluator, while $c_*$ is the fixed surplus of the rational-price construction, with the stated smaller $1/100$ regime for the earlier pinned dictionary results; Theorem~\ref{thm:full-deterministic-split} extends the deterministic split-array density to every fixed surplus.
\begin{center}
\small
\begin{tabular}{@{}p{.19\linewidth}p{.36\linewidth}p{.36\linewidth}@{}}
\toprule
 & Original construction (Thm. 1.1) & Rational-price construction (Thm. 12.1) \\
\midrule
Exact loss & Positive algebraic descriptor, efficient numerical evaluation and explicitly encoded threshold comparisons & Positive polynomial-bit rational table, polynomial-time exact computation; optional normalization \\
Attainment & Independent real and complex switches & Independent real and complex switches \\
Surplus & Original certified distinguished core, fixed $\delta$ & Distinguished rational subarray, fixed $c_*$; smaller pinned variant as stated \\
Output & Unconditional exponential literal-array lower bound in the arithmetic-chain parameter & Sharp $2^{\Theta(r^2)}$ literal array/list law; distributed and intrinsic bounds (Cor. 12.2--12.4); full deterministic split density (Thm. 12.5) \\
Proof volume & Technical Proof Supplement~\cite{proofcollection}, exact source page locators throughout Sections 2--11 & Capstone Proof Collection~\cite{capstoneproof}, Parts A--B for Thm. 12.1; Parts C--D for Cor. 12.2; Part E for Cor. 12.3; Part F for Cor. 12.4; Parts G--H for Thm. 12.5 and Cor. 12.6 \\
\bottomrule
\end{tabular}
\end{center}
\noindent The original proof-collection page numbering in \cite{proofcollection} is retained. The capstone collection has its own reading guide and preserved local source numbers.

\par\medskip
\noindent{\setlength{\fboxsep}{9pt}\setlength{\fboxrule}{.65pt}%
\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{theorem}[Computational universality of certified tensor ill-posedness]\label{thm:complete-evaluator}
There is an absolute $\delta>0$ and a deterministic polynomial-bit rational three-factor construction, with an explicitly distinguished full incidence core of true common border rank $r$, having the following simultaneous properties. For every original integer budget $r\le j\le(1+\delta)r$:
\begin{enumerate}
\item The positive squared optimal errors $E_{j,\R}$ and $E_{j,\C}$ have finite exact algebraic descriptions, and satisfy the affine budget laws
\[
 E_{j,\R}=E_{r,\R}-n^2\sigma^2(j-r),\qquad
 E_{j,\C}=E_{r,\C}-n^2\sigma_+^2(j-r),
\]
where $n,\sigma,\sigma_+$ are explicitly known positive rational parameters. Attainment in the two fields is independently controlled by two Boolean predicates.
\item A third independent Boolean predicate controls actual literal output. In the easy case a polynomial-bit rational list achieves squared loss at most $2E_{j,F}$; in the hard case every admissible rational or Gaussian-rational reconstructed array at this same relative accuracy has exponentially many printed bits in the arithmetic-chain length, even when its factors are arbitrary in $F$.
\item On this \emph{same fixed input}, each $E_{j,F}$ is numerically evaluable to any prescribed $b$ relative binary digits by a deterministic algorithm taking time polynomial in the input length and $b$. Its exact ordering relative to any explicitly encoded rational or real algebraic threshold is also decidable in polynomial time in the combined input and threshold bit lengths, including equality. More generally, the exact sign of any explicitly dense univariate rational polynomial at this scalar optimum is decidable in polynomial time in its combined description length. Real algebraic thresholds are specified by an explicit polynomial and a rational isolating interval.
\end{enumerate}
The full designed core, not the augmented target, certifies the original starting budget. No marker terms are charged to that certificate. The construction supplies an exact succinct algebraic value rule and a polynomial-time numerical evaluator, not a claim of a polynomial-bit rational exact value.
\end{theorem}
\end{minipage}}}
\par\medskip
\noindent The proof of Theorem~\ref{thm:complete-evaluator} is given in Section~\ref{sec:capstone-evaluator}; the preceding sections establish its geometric and arithmetic ingredients.

\section{Elementary approximation geometry}\label{sec:basic}
For comparison, bounded existential polynomial systems can already be encoded into an affine space of matrices whose distinguished rank-one point exists precisely when the system is feasible. The associated slice tensor has a flattening certificate for its border rank, but its actual rank and approximation mass may differ. A full elementary construction is in \cite[pp. 378--389]{proofcollection}. The direct example motivates the two spectral tools below, which will be used at the original length rather than at an artificially enlarged budget.

\begin{lemma}[Strict matrix truncation]\label{lem:strict}
Let $A=D+E$ be the singular truncation of a matrix to rank $j$, with gap $\sigma_j>\sigma_{j+1}$. Every rank-$j$ matrix $Y$ satisfies
\[
 \|A-Y\|_F^2-\|E\|_F^2
 \ge (1-\sigma_{j+1}/\sigma_j)\|Y-D\|_F^2.
\]
\end{lemma}
\begin{proof}
If $E=0$ this is immediate. Otherwise $D$ also minimizes the rank-$j$ distance to $D+(\sigma_j/\sigma_{j+1})E$, whose top and tail singulars meet only at the boundary. Expand this optimality inequality to obtain $2\Re\langle E,Y-D\rangle\le(\sigma_{j+1}/\sigma_j)\|Y-D\|^2$. Expanding the claimed excess gives the conclusion.
\end{proof}

The direct-sum family also admits an exact count of the infeasible blocks through a substitution argument, without assuming general tensor-rank additivity; see \cite[pp. 378--382]{proofcollection}. We need the stronger physical proportional construction below, not that family-dependent count.

\section{The identity marker and positive relative error}
\begin{lemma}[Identity marker]\label{lem:marker}
Let $A$ have matrix factors of dimension product $d$ and core slices in the third mode, with Euclidean border rank at most $r$. For $\sigma>0$ append the $d$ matrix coordinate units multiplied by $\sigma$ as new third-mode slices; write $T=[A\mid\sigma I_d]$. Then for every $r\le j\le d$,
\[
 E_j(T)=\sigma^2(d-j).
\]
The full $d$-term exact list of coordinate products is shortest. At equality a length-$j$ actual optimum must fit the entire core exactly. Conversely if the core has an exact list of length at most $j$, the marked optimum is attained over $\R$ or $\C$.
\end{lemma}
\begin{proof}
Vectorize matrix slices. The identity suffix of any $j$-term approximation has matrix rank at most $j$, so its squared loss is at least $\sigma^2(d-j)$; the squared core error is nonnegative. For the upper take an approximating core list of length $r$. Select independent spanning matrix products, append actual coordinate products until their span $V$ has dimension $j$, and choose marker coefficients so that the suffix is $\sigma P_V$, the orthogonal projector. Since its loss is exactly the stated lower bound, let the core error tend to zero. If the core list is exact this gives equality directly. The identity suffix also has rank $d$, proving shortest length. Over an embedded conjugation-stable field the same exact construction works from a same-field exact core list: its Gram inverse lies in that field. Equality over an arbitrary non-conjugation-stable field need not follow from this argument.
\end{proof}

\section{Unrestricted positive-relative-error output separation}\label{sec:positive}
At fixed positive relative slack, a large exact representation or a large asymptotic pole order does not by itself force large approximants. The construction here uses actual approximate arithmetic with tolerances, not just exact feasibility.

\begin{theorem}[Literal output obstruction at absolute proportional surplus]\label{thm:positive}
Given a Boolean 3CNF $\psi$ and a chain length $N\ge\operatorname{size}(\psi)$, one can construct in deterministic polynomial time a rational three-factor core $A$, with true common real/complex border rank $r=\operatorname{poly}(N)$, and a rational marker tensor $T$ with exact table $E_j=\sigma^2(d-j)$ on $r\le j\le d$, positive for $j<d$. Here $\sigma>0$ is dyadic with polynomial bit size, $d\ge4(1+\delta)r+4$, and the complete shortest $d$-term list is supplied. For an absolute $\delta>0$, at every original allowed budget $r\le j\le\lfloor(1+\delta)r\rfloor$, the following hold over both real and complex fields:
\begin{enumerate}
\item if $\psi$ is satisfiable, an actual rational or Gaussian-rational list of polynomial literal bit length achieves squared loss at most $2E_j$, computable given a satisfying assignment;
\item otherwise every actual real or complex list of squared loss at most $2E_j$ has $\log_2\mass\ge c2^N$ for some absolute $c>0$, and every literal rational or Gaussian-rational output has length $\ge2^{\Omega(N)}$;
\item the optimum is nonattained in both branches.
\end{enumerate}
The common true reference border rank and full error table have a polynomial-size proof-carrying certification, using local circuit identities for the upper core degeneration. The conclusion does not require reconstruction constraints. It is not a lower bound against arbitrary succinct output or unit-cost algebraic encodings, nor does it assert independently variable attainment on this same numerical family.
\end{theorem}

The following approximate-testing statement is the significant new arithmetic ingredient. Full local constants, exact grid rounding and proof of its interface to the actual numerical geometry are in \cite[pp. 489--493, 494--499, 500--503, 504]{proofcollection}. We give the estimates to show why they suffice at polynomial-bit accuracy.

\begin{lemma}[Tolerant additive arithmetic tester]\label{lem:tolerant}
A rational fixed-menu affine/quadratic circuit of size $m$, with a fixed number of external public scalar tags, has a polynomial-size bounded-incidence amplified primitive system with perfect exact completeness. If a real or complex received assignment of magnitude at most $H\ge1$ fails at most an absolute fraction $\gamma$ of primitive tests at tolerance $d>0$, there is an original assignment over the same archimedean field with exactly the same public tags, all residuals at most $Kd$, and magnitudes at most $\operatorname{poly}(m)(H+1)$, provided $Kd\le1$, where one may take
\[
 K=(C(H+1)m^C)^{C(1+\log m)^2}.
\]
\end{lemma}
\begin{proof}[Proof mechanism]
Use the local additive code for a fixed-size powered constraint and its finite auxiliary grid. Fix the actual midpoint linear identities whose residuals are small. Orthogonal projection to their common exact nullspace changes grid values by $O(d)$, since only finitely many fixed integer test matrices arise. The abelian-group midpoint decoder now gives exact directional differences for a large fraction of pairs; the original differences approximate these to $O(d)$. Tests of the fixed constant and external public values force the decoded constants/tags within that error. For the quadratic linearization, the random Boolean bilinear test controls $u^t(X-xx^t)v$ on a large fraction of independent $u,v$. Varying one bit of each yields a four-point difference equal to any selected entry; if one entry were large, at least one quarter of choices would violate the tolerance. Thus all local original gate residuals are $O((H+1)d)$.

Select one representative decoded tuple per powered vertex. Two good codewords both close on more than $3/4$ of the received positions must have each coordinate close, by a simultaneously correct bit pair. Substitution therefore loses a fixed factor in the bad fraction and a polynomial factor in tolerance. To use the \emph{exact} alphabet-independent graph powering steps of \cite{stade}, restore the new structural equalities by globally shared, randomly shifted rounding grids (separately in real and imaginary parts). Mesh $C m^2d'$ makes any joined pair at distance $O(d')$ round differently with probability $O(m^{-2})$. One global shift has that small additional bad fraction. Public tags remain fixed, not rounded. The old arithmetic predicates are now interpreted with enlarged tolerance, but the new graph structural equalities are exact. Hence the graph amplification inequalities apply to their actual alphabet. One reverse round contracts the failure fraction by $1/2$ up to $O(m^{-2})$, with tolerance multiplied by at most $(C m(H+1))^C$ and magnitude by a fixed factor. The final equality-copy splitting is treated with the same global rounding. Iterating $O(\log m)$ rounds and taking the initial fraction small gives fewer than $1/m$ original failures; all original equations therefore satisfy the enlarged tolerance. The displayed $K$ bounds every accumulated enlargement and ensures all grid meshes are small.
\end{proof}

\subsection{A raw chain with three genuine public scalars}
Use public moving scalars $a,s,\lambda$, bit variables $B_i$ with $B_i^2=sB_i$, and raw constraints
\[
 x_0=a-s,\quad x_{i+1}=x_i^2\ (0\le i<N),\quad
 \lambda=x_N+s^3 .
\]
For each clause use its three scaled false indicators $W_i=B_i$ or $s-B_i$ and require $sV=W_1W_2$, $VW_3=0$. Expand the few cubic and affine equations into ordinary fixed-menu gates. The common raw zero base is exact irrespective of $\psi$. The amplified bases are genuine rational evaluations of the additive tester, including its literal-one auxiliary. They have polynomial bit size.

Suppose the actual numerical physical decoder has returned public values $|a|,|s|,|\lambda|\le B\tau$, nonzero $\lambda$, with scalar data magnitude $\le B$, $B=2^{\operatorname{poly}(N)}$, and fewer than $\gamma$ bad primitive equations at tolerance $B\tau|\lambda|$. Lemma~\ref{lem:tolerant} gives original residuals at most
$\Delta=B'\tau|\lambda|$ with $B'=2^{\operatorname{poly}(N)}$, and the same actual public tags. Choose $\tau\le2^{-\operatorname{poly}(N)}$ sufficiently small for the hypothesis.

If $\psi$ is unsatisfiable, then $|s|^2\le C\Delta$. Indeed if not, the normalized variables $B_i/s$ nearly solve $z^2=z$ in modulus and are close to actual Boolean values; all normalized indicator and product constraints have small defects after division by $s$ or $s^2$. A clause falsified by the rounded bits has normalized $V,W_3$ each bounded away from zero, contradicting the last product relation. This reasoning works over $\C$ as well as $\R$. Hence $|s|^3\le CB\tau\Delta$. Starting with the small $a-s$, the squaring map contracts on the disk of radius $1/4$; the approximate chain differs from $(a-s)^{2^i}$ by at most $2\Delta$ at every step. Absorbing the terminal errors relative to the \emph{same nonzero} $\lambda$ yields
\begin{equation}\label{eq:hardterminal}
 |\lambda|\le |a-s|^{2^N}+C\Delta+CB\tau\Delta
 \quad\Longrightarrow\quad
 |\lambda|\le2(2B\tau)^{2^N}.
\end{equation}
This is a true approximate comparison, not an assertion that small residuals imply exact Boolean feasibility without normalization.

For a satisfying assignment take $a=s=t$, bits $t$ times their Boolean values, zero chain and $\lambda=t^3$. For every formula an unconditional fallback is $a=t,s=0$, all bits and clause products zero, $x_i=t^{2^i}$ and $\lambda=t^{2^N}$. Both satisfy every raw equation exactly. Exact additive tester completeness gives polynomial arithmetic circuits for the lifted logical motion with rational base and contact at least one.

\subsection{Actual numerical physical recovery}\label{sec:physical}
The physical decoder required above is not assumed from the purely formal compiler. Use the bounded-symbol incidence family and its tame numerical label recovery, actual full-radix diagonal calibration, and arbitrary permutation normalizer. The complete proof of the following interface, including deterministic sampler and original-error constants, is in \cite[pp. 290--291, 338--342, 357--359, 489--493, 494--499, 504]{proofcollection}.

For input error $\epsilon$ small at reciprocal polynomial-bit onset and actual length at most $r+k$, the two-frame geometry supplies a common nonzero scalar $\lambda$ and macro gate matrices near their prescribed bases, with
\[
 |\lambda|\ge B^{-1}/\mass,\qquad
 |\lambda|\le B\tau,\qquad \tau\le B\epsilon^c
\]
for fixed $c>0$, and every ordinary gate/terminal residual of rank $O(k+1)$ plus norm $O(B\tau|\lambda|)$. The quantitative label assignment uses maximal-volume actual rank-one generators of a short quotient span, actual normalized secants and two diagonal leverage banks. It does not invert a possibly ill-conditioned approximate quotient or use an exponentially long sequence of scale thresholds. All constants here are reciprocal-tame, $B=2^{\operatorname{poly}(N)}$. Choose nominal double surplus for the geometry, then shrink the actual absolute fraction.

Pack the ordinary scalar positions in one diagonal slot of a full legitimate fixed-prime radix. The number of slots and prime are fixed; the word side is polynomial in $N$. Actual initial digit gauges, fixed-phase pins and spare-slot commutation tests preserve the same rank-plus-norm allowance. A fixed-degree separable rational restriction of scalars uses bounded spectral gaps for the designated sector; the hard inequality \eqref{eq:hardterminal} holds even for complex decoded scalars from real input. No assertion of realness is needed for this two-field lower bound.

The bounded occurrence hypothesis now has a second use. For each fixed operand port partition the row-to-input lookups into a fixed number of injective partial matchings, extending each to an actual permutation of the word. Pin the moving permutation matrix by the calibrated normalizer. Its repaired monomial weights are near one, not necessarily exactly one. The row-masked copy equation
\[
 R(WU_\pi-U_\pi U)=0
\]
cancels these weights, and their tame lower magnitude controls all incorrect copies. Each gate is a diagonal scalar test on a fixed mask; near-base idempotents correct masks at the same rank-plus-norm cost. Public tags $a,s$ are compared across two independent slots and one representative with at most average exceptional pairs is chosen, giving a genuine shared scalar at the same error. The terminal tag is precisely the already extracted $\lambda$. Thus the raw public values are not independently rounded by a tester. Each logical row error repeats with the other-slot multiplicity, dividing the total rank allowance by exactly that multiplicity. Bounded incidence and the fixed gate count discard at most $\gamma$ of actual primitive tests, once $k/r$ is small. This realizes exactly the premise of Lemma~\ref{lem:tolerant}, with actual numerical tolerance $O(B\tau|\lambda|)$. Importantly the reduction needs no polynomial-width repair for arbitrary matrix programs; its logical program is diagonal.

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
Choose $\epsilon_0=2^{-\operatorname{poly}(N)}$ so that all the above estimates and absorption in \eqref{eq:hardterminal} hold. On negative inputs, combining \eqref{eq:hardterminal} with the actual lower bound $B^{-1}/\mass\le|\lambda|$ gives $\log_2\mass\ge c2^N$. At polynomial format and length, at least one term has mass $\mass/j$. The product of its three largest coordinate magnitudes is at least its mass divided by the square root of the product of its three factor dimensions. One coordinate therefore has logarithmic magnitude $\Omega(2^N)$; printing a rational or Gaussian-rational coordinate of that magnitude requires that many bits. This is an unconditional literal encoding obstruction, not contingent on SAT being computationally hard.

The short exact motion $\lambda=t^3$ on positive inputs gives an actual length-$r$ rational formal lift with a bounded-order truncated polynomial numerator at precision one. Its coefficients have polynomial bit size by fixed-order truncation of all local rational arithmetic circuits and the fixed matrix inverse formulas. Taking sufficiently small polynomial-bit dyadic $t$ gives a polynomial-bit approximation at the desired tolerance. The unconditional fallback gives the true core border-rank upper, with the reference flattening providing the lower. Its proof-carrying certificate consists of the repeated-squaring circuit and local linear-kernel/grid identities for each tester and graph step. For a local kernel $M$ and its basis $B_0$, a rational left inverse on its image supplies an identity $B_0L=I-RM$. Thus previously certified local equations imply the correctness of every next encoded tuple by an explicitly checkable linear identity. Each arithmetic, midpoint, rank-one or endpoint code identity has a fixed bounded number of local operands; formal polynomial substitution can be checked locally, without expansion of the whole circuit. This is polynomial-size certification in a local identity-proof model. It is not a general polynomial identity testing claim and does not imply a sparse expanded polynomial factor certificate of the same size.

Even on positive inputs the core is not attained: an exact finite-mass list would be a fit at every sufficiently small error, contradicting $B^{-1}/\mass\le|\lambda|\le B\tau$ as $\tau\to0$. Finally use Lemma~\ref{lem:marker} with dyadic $\sigma\sqrt d\le\epsilon_0$ and pad $d\ge4(1+\delta)r+4$. Relative loss at most $2E_j$ implies core error at most $\sigma\sqrt{d-j}\le\epsilon_0$, so every negative actual list satisfies the lower bound. On positive inputs use a short core fit at error at most $\sigma$ and set the marker output zero; its squared error is at most $\sigma^2(d+1)\le2\sigma^2(d-j)$. Identity lower certifies the full table and shortest list. Marker equality forces exact core fit, hence nonattainment in both branches. All constructed target bits, including the precision scale, are polynomial in $N$.
\end{proof}

Theorem~\ref{thm:positive} imposes no linear identities on the approximating tensor. It is stronger in that respect than constrained fixed-error problems, where exact linear readouts of the reconstructed tensor can enforce arithmetic predicates and even arbitrary truth vectors. Those constrained constructions and their discontinuity at positive readout tolerance are recorded in \cite[pp. 419--421, 422, 589--598]{proofcollection}. They must not be substituted for the unrestricted lower just proved. The lower is exponential in $N$ and therefore stretched exponential in the polynomially related printed input size and rank unless a linear-size encoding is additionally proved. In this preliminary fixed-relative-error family, neither branch attains its infimum; the independent attainment switches are introduced in Theorem~\ref{thm:unified-independent}.

There is a complementary sparse polynomial degeneration certificate at the original reference budget, and a separate exact bounded-output decision result. Their proofs and scope are in \cite[pp. 455--463, 480--481]{proofcollection}; neither replaces the unrestricted actual-output bound of Theorem~\ref{thm:positive}.

\section{Attained hard approximation at the original reference length}

At the reference length, an explicit real rational Taylor anchor yields deterministic attainment. This is a separate resource theorem: the actual optimum is attained over both real and complex fields, but the reference is below the new target's true border rank, and a small exact error certificate is not presently known.

\begin{theorem}[Deterministic attained hard input]
For every sufficiently large integer $N$, there is a deterministically constructed polynomial-bit rational three-factor tensor $T_N$ and reference $r=\operatorname{poly}(N)$ such that over both $F=\mathbb R,\mathbb C$:
\begin{enumerate}
\item the true length-$r$ optimal Frobenius error $e_{r,F}$ is strictly positive and attained by an actual product list;
\item every actual list of length at most $r$ with error at most $C_0 e_{r,F}$, for any fixed $C_0\ge1$, has $\log_2\mathcal M\ge c2^N$ and hence literal rational or Gaussian-rational output length $\Omega(2^N)$;
\item for $C_0>1$ there exist such rational or Gaussian-rational admissible lists by density.
\end{enumerate}
At the original hard source's fixed proportional budget interval the output lower persists, but no attainment theorem for larger budgets is claimed. The new $T_N$ has flattening rank greater than $r$. No independent Boolean attainment bit, exact infimum value, or polynomial-height algebraic exact minimizer is asserted.
\end{theorem}

\paragraph{Taylor anchor and actual label stability.}
Use the raw squaring tape $x_0=a$, $x_{i+1}=x_i^2$, $\lambda=x_N$ in the verified full-radix numerical incidence compiler. Its rational hard core $A$ has a length-$r$ exact formal rational path with raw $a=t$ and $\lambda=t^{2^N}$. The actual upper tensor array $A(t)$, after cancellation of the common pole in the reference formula, is analytic at zero with
\[
 A(t)=A+tA_1+O(Bt^2),\qquad B=2^{\operatorname{poly}(N)}.
\]
The first jet has polynomial bit height: truncate the fixed local arithmetic DAGs, rational graph upper and fixed coordinate reads to degree one. On a reciprocal-tame disk their array entries are uniformly tame, by bounded polynomial gate operations and tame base inverses; Cauchy estimates give the displayed remainder. This does not estimate the individually divergent factor vectors.

Choose a positive polynomial-bit dyadic $t_0$ small enough. Set $T_0=A+t_0A_1$. If its first flattening still has rank $r$, append a slice $t_0^2 E$ on a fresh first coordinate, with $E$ a matrix unit outside its row span; pad original sites by zero coordinates if necessary. The resulting $T$ has strictly positive rank-$r$ error by closedness of matrix rank, and $e_{r,F}\le B t_0^2$ from the actual path $A(t_0)$. Every near-optimal list is therefore within $O(Bt_0)$ of $A$ after projection, and already satisfies the actual exponential mass lower.

To prove attainment, consider any near-optimal list at error $O(Bt_0^2)$ to $T$. After projecting the optional appended slice out, its paired slice span has exactly dimension $r$ by a fixed tame independent unfolding minor. All $r$ paired factor directions are independent. The geometric reference-length label identification matches them uniquely to original labels. In each fixed affine rank-one chart the derivative modulo the reference slice span is injective, since the original tangent intersects that span only radially. The derivative has a reciprocal-tame singular lower bound by fixed rational minors. The actual moving span at $t_0$ is $O(Bt_0)$ from the original, so integration of the chart derivative along the chord from the actual to the true moving rank-one point, subtracting the fixed base derivative, improves the label discrepancy to $O(Bt_0^2)$. It uses no inverse of the full ill-conditioned paired factor basis.

\paragraph{Positive common scalar and compactness of every term.}
Recover the ordinary graph variable for raw $a$ from these moving labels by the actual fixed local graph coordinate inverses. Axis and pair-sum gauges are near the identity and their exact upper-path choices fix the raw scalar. Thus before calibration this matrix is $t_0I+O(Bt_0^2)$. Tame bounded changes of basis preserve the scalar; any downstream rank $O(1)$ repair affects only $O(1)$ logical rows, so the calibrated diagonal scalar and common tag have a surviving row with $|a-t_0|\le B t_0^2$. This argument does not require the downstream $O(k+1)$ rank tolerance to vanish at $k=0$. The relative squaring comparison consequently gives
\[
 |\lambda-a^{2^N}|\le B t_0|\lambda|,\qquad
 |\lambda|\ge \tfrac12(t_0/2)^{2^N}>0.
\]
The lower bound is fixed for this input, independent of which near-optimal list is chosen.

All row/sample labels are retained at reference length. In the last-factor square matrix $L$, the sample minor is tame invertible and its row Schur complement is $\lambda G$ with $G,G^{-1}$ bounded: the actual reference row-coefficient relation and independent normalized row basis give $\operatorname{diag}(c_i) T_{
m row}=I+O(Bt_0)$, $c_i\asymp\lambda^{-1}$. Hence $\|L^{-1}\|\le B/|\lambda|$. Contract the entire fitted tensor, including any appended slice, with a fixed middle-mode covector nonorthogonal to all base middle labels. Writing the contraction as $F\operatorname{diag}(\varphi(v_i))L$ bounds every original first-factor column by $B/|\lambda|$. The normalized other factors have tame norms. Thus every near-optimal list has bounded mass in this fixed instance. A normalized minimizing sequence is compact over either complete field, giving an actual attained optimum. The full proof, with the rank-$O(1)$ tag clarification, is in \cite[pp. 653--656, 657]{proofcollection}.

\section{Literal complexity of the reconstructed tensor, not just its factors}

\begin{theorem}[Actual array resource obstruction]
For the original hard Boolean core $A_\psi$ of Theorem~\ref{thm:positive}, on an unsatisfiable input, every actual tensor array $D$ of ordinary rank at most $j$ over either real or complex field within its reciprocal polynomial-bit hard tolerance has the following property for every $r\le j\le(1+\delta)r$:
\[
\begin{aligned}
 H_{\rm literal}(D)&\ge\frac{2^N}{\operatorname{poly}(N)}
 &&(D\in\mathbb Q\text{ or }\mathbb Q(i)),\\
 [K:\mathbb Q](1+H_W(D))&\ge\frac{2^N}{\operatorname{poly}(N)}
 &&(D\text{ over a number field }K).
\end{aligned}
\]
Here the heights refer to entries of the reconstructed array, not factor coordinates. The decomposition is allowed arbitrary actual real or complex factors. For the original identity-marker family the same conclusions hold at factor two in its true exact positive squared error table throughout the permitted budgets. On satisfiable inputs a polynomial-bit reconstructed array is available given an assignment. Both branches of that marker family remain nonattained.
\end{theorem}

The proof is a determinant extraction, rather than estimating bit lengths of an unknown factor list. Let the actual number of independent paired factors be $r\le\ell'\le r+k$, with sample count $a$ and row count $b=r-a\asymp r$. The actual sample elimination, common scale and tame maximum-volume projected row basis give a decomposition $L=L_{\rm low}+L_{\rm sm}$ of the normalized last-factor matrix with
\[
 \operatorname{rank} L_{\rm low}\le a+O(k+1),\qquad
 \|L_{\rm sm}\|\le B|\lambda|.
\]
The rank-error part absorbs all exceptional rows and directions. The actual first-factor matrix $F$ restricted to $r$ fixed independent first coordinates similarly has a bounded part $F_{\rm bd}$: choose a tame independent coordinate minor of at least $r-u-O(k+1)$ matched paired labels, where $u$ is the fixed ordinary reference dimension; multiplication by its right inverse reads bounded columns of the actual reconstructed unfolding. Then
\[
 \|F_{\rm bd}\|\le B,\qquad \operatorname{rank}(F-F_{\rm bd})\le u+O(k+1).
\]
Both statements avoid a moving ill-conditioned basis inverse.

Choose the integer middle covector $(1,z,\ldots,z^{m-1})$ with a positive integer $z\le\ell'(m-1)+1$ avoiding the zeros of all nonzero middle factors. Its coefficient bits are polynomial; no lower on its evaluations is needed. Its actual square contraction $B_\varphi=F\operatorname{diag}(\varphi(v_i))L$ has rank at least $r-k$ by Sylvester's inequality and fixed first/last unfolding rank lower bounds. Expanding with the two bounded pieces gives rank at most $a+u+O(k+1)$ plus norm $B|\lambda|$. Any nonzero minor $\Delta$ of size $r-k$ therefore satisfies
\[
 0<|\Delta|\le B^{r-k}|\lambda|^{c r},
 \qquad \log_2(1/|\Delta|)\ge c' r2^N ,
\]
by the actual exponential terminal bound and a fixed sufficiently small proportional surplus. This determinant is an integer contraction of coordinate entries of $D$, independent of their factors' field. Clearing all printed rational/Gaussian denominators bounds its inverse logarithmic magnitude by $\operatorname{poly}(N)(1+H_{\rm literal})$. For an algebraic array the normalized placewise determinant height is at most the sum of entry heights plus $\log((r-k)!)$; the product formula bounds $-\log|\Delta|$ at the actual embedding by $[K:\mathbb Q]h(\Delta)$. This proves both lower bounds. Identity-marker projection gives the exact stated relative-error consequence. Full proof in \cite[pp. 658--661]{proofcollection}.

In particular the attained Taylor anchor on the raw squaring chain has an actual nearest array obeying these same resource bounds whenever it is algebraic (apply the inactive-Boolean/pure-chain instance of the contraction proof to its projected array). Thus merely supplying such an exact optimizer as a polynomial-bit rational array cannot coexist with this unchanged hard source. However this says nothing about a succinct algebraic description, or a closure optimizer of ordinary rank above the permitted length. It is not a general impossibility theorem for other attained-hard constructions.

\section{Boolean-controlled hard attainment and algebraic loss}
\begin{theorem}[Hard attainment switch with exact affine error table]
A polynomial-bit rational target containing a specified slice core of true
common border rank $R$ can have its attainment throughout an absolute
proportional surplus interval controlled by a Boolean formula $\phi$,
while every actual ordinary fit at factor-two squared loss has exponential
literal reconstructed-array size. Both fields give attainment exactly when
$\phi$ is satisfiable. For $j=r+k$ the positive squared loss satisfies
\[
                  E_j^F=e_F+\sigma^2(D-k),
\]
where $R=r+m+1$, $e_F$ is a single fixed rank-$r$ reference infimum independent
of $j$ and $\phi$, and all other terms are supplied rational data. The same
affine value formula holds at $0\le k\le m$, where both Boolean branches
attain. No exact polynomial-size representation of $e_F$ is asserted.
\end{theorem}
The original hard columns and a weighted rational Taylor anchor supply a
positive attained reference infimum. Add tangent and Boolean marker blocks,
with a rational orthogonal projector target. The weighted trace deficit and
conorm estimates bound the off-block leakage of any competing span. Global
single-product recovery in the actual common incidence frame separates the
old labels; transverse secants limit their number to $r$. A holomorphic
two-root argument bounds the product count in a tangent block, and a
Vandermonde readout conditions the Boolean directions. The selected extra
generators can then be eliminated by physical mode maps fixing the old block,
with exact quadratic price controlled by the off-block leakage. Strict
penalties give the displayed exact lower bound; equality forces actual
marker products in the Boolean blocks beyond budget $r+m$.
Full proof and the same-source compatibility of the three hypotheses are in
\cite[pp. 682--684, 769--777, 778--782]{proofcollection}. The underlying source compiler
and incidence theorems are the explicit inherited proofs, not assumptions
of a different source geometry.

\paragraph{Exact but potentially large algebraic value.}
For any rational reference tensor and fixed ordinary length, realify the
factor coordinates $x$ and write $F(x)$ for the squared loss. The coercive
perturbation $F_u=F+u\sum x_i^8$ has finite stationary multiplication algebra,
with monomial basis of dimension $7^n$ determined by the pure degree-seven
leading monomials of its gradient equations. The lowest Laurent coefficient
of the characteristic polynomial of multiplication by $F_u$ contains the
limiting optimum among its rational-polynomial roots. Eventual real trace
signatures distinguish rational thresholds lying strictly above the true
infimum, selecting its exact algebraic root even without attainment.
The full rule and its limitations are in \cite[pp. 778--782]{proofcollection}.
This gives an exact algebraic description, not a polynomial-size
expanded certificate or rationality assertion.

\subsection{Independent real and complex attainment switches}
\begin{theorem}[Field-separated attainment at hard relative error]
For independently chosen Boolean formulas $\phi_\R,\phi_\C$ there is a
polynomial-bit rational target of the preceding type containing a certified
true enlarged common-border-rank core, with a fixed positive proportional
surplus interval. For each field $F$ at every budget in this interval its
positive optimum is attained exactly when $\phi_F$ is satisfiable.
Every actual ordinary rational or Gaussian-rational array at factor-two
squared loss still has exponential literal output size. The affine tables are
\[
\begin{split}
 E_j^\R&=e_\R+\sigma^2(D_L-k)+\sigma_+^2D_H,\\
 E_j^\C&=e_\C+\sigma^2D_L+\sigma_+^2(D_H-k),
\end{split}
\]
for $j=r+k$, where $D_L,D_H$ are the two marker dimensions,
$\sigma_+^2>\sigma^2>0$ are supplied rational weights and $e_F$ is the
reference value of the preceding theorem. All four combinations of attainment
are possible. The exact reference errors are subsequently supplied by
Theorem~\ref{thm:unified-independent}, using its explicit encoding convention.
\end{theorem}
The lower marker bank is real. A second bank has two disjoint conjugate
complex sectors obtained from a real symmetric-traceless two-dimensional
construction; a real product cannot be close to one sector since its conjugate
occupancy is the same. The higher weight makes the complex optimum select the
high bank. In the real case actual mixed-coordinate leakage controls any
possible high-bank trace by a tame multiple of the old-block leakage.
For two nearby tangent products the normalized \emph{true} secant is used:
its mixed pivot-row and pivot-column differences are bounded directly by
the leakage, with no reciprocal dependence on the separation of the two
products. The strict penalty obtained by choosing the difference of weights
sufficiently small then forces equality to remain in the assigned marker bank.
The rank-preserving transfer and all four attainment choices are established in
\cite[pp. 685--689]{proofcollection}. The finite selector in Theorem~\ref{thm:unified-independent} below supplies a short algebraic descriptor, rather than a polynomial-size expanded or efficiently comparable numerical value.

\begin{corollary}[An independent literal-output switch]
The separate real and complex attainment decisions can coexist with a third
independent Boolean input that selects polynomial-bit versus exponentially
long literal reconstructed arrays at factor-two squared loss over both
fields. The construction retains the certified enlarged core and fixed
proportional surplus, and the field-specific affine error identities with
reference values depending on this third input.
\end{corollary}
Extend the actual scalar program by the ordinary gate $s^2=a^2s$.
The hard path has $s=0$, and the easy path has $s=a^2$. Their common first
Taylor jet preserves the same anchored reference. In either case, a putative
zero terminal scalar along a near-minimizing reference sequence contradicts
the actual pinned nonzero $a$: on the second branch the high power is strictly
smaller than the $a^6$ term even over the complex field. The full compactness
and loss arguments therefore persist. For the easy branch a fixed-order
rational truncation of the actual calibrated list gives a short array, and
additional marker directions without product points make the zero-marker
fit satisfy the factor-two requirement with strict slack. For the hard branch
physical restriction to the original source gives the determinant lower
bound. See \cite[pp. 690--692]{proofcollection}. The finite exact descriptor is supplied below; no claim is made of
efficient absolute numerical evaluation of the reference optimum.

\subsection{The unified theorem with a finite exact algebraic certificate}
We use the following encoding convention. A \emph{succinct algebraic
descriptor} specifies a univariate determinant by its dimensions and
polynomial-time indexed entry rules, an integer coefficient extraction,
and a finite root-selection rule; integers and dyadic exponents are
written in binary. Evaluation of a descriptor may take exponential
resources. In particular this is not a claim of a short rational value,
an expanded isolating polynomial of polynomial size, or a polynomial-time
numerical comparison algorithm.

\begin{theorem}[Unified independent attainment and literal-output theorem]
\label{thm:unified-independent}
For the actual polynomial-bit rational family of the preceding two results,
all three independent Boolean choices (real attainment, complex attainment,
and polynomial-bit versus reconstructed-array output exponential in
the chain parameter $N$ at factor-two squared loss over both fields) can be made simultaneously.
The specified slice core has certified true border rank $R$
over both fields, with a fixed positive proportional surplus
interval. At every budget in that interval the positive optimal squared
loss is given exactly by the corresponding affine table, with a supplied
polynomial-length succinct algebraic descriptor for its reference offset
$e_F(\psi)$. For each fixed numerical instance $\psi$ the descriptor is
independent of the two attainment inputs. No restriction is imposed on
the admissible reconstructed tensor array beyond ordinary length and the
error requirement.
\end{theorem}

\begin{proof}
The unconditional construction of the preceding corollary fixes the
rational reference array $C(\psi)$ and its length $r$. Each offset $e_F$
is the unrestricted infimum of the real polynomial
$G_F(x)=\|C(\psi)-\sum_{i=1}^r u_i\otimes v_i\otimes w_i\|_F^2$,
realifying the factors over $\C$. Its degree is at most six, and its
number of variables and rational coefficient-list size are polynomial
in the input size. Zero products allow all shorter lists. In particular
the reference is not a restricted optimization problem.

For clarity, the finite selector used here is stated explicitly.
Clear the denominator of $G_F$ by a positive integer $A$, and let
$M\ge10$ bound its variable count and the bit lengths of the resulting
integer coefficients and $A$. Set
\[
 B=2^{(M+10)^4},\quad u_0=2^{-B^{10}},\quad
 \rho=2^{-B^5-3}.
\]
Perturb $G_F$ by
$u\sum_i(x_i^8-8\cdot2^{21i}x_i)$.
For nonzero $u$ the stationary quotient has monomial basis
$0\le\deg_{x_i}\le6$, by the coprime leading monomials $x_i^7$.
A scaled multiplication determinant $R(u,z)$ is obtained from the rules
\[
 x_i^7\longmapsto 2^{21i}-\frac{\partial_i(AG_F)}{8Au}.
\]
With $p=6n+8$ rounds, the integer scale is $A(8Au)^p$.
To specify the matrix without expanding powers, let $J$ embed a
standard-basis column as the initial polynomial, $T$ be a single
integer reduction round on monomials of degree at most $p$, and $Q$
read out the standard monomials. The multiplication matrix is
$W=QT^pJ$. The indexed determinant uses the block equations
\[
 y_0-Jb=0,\quad y_i-Ty_{i-1}=0\ (1\le i\le p),\quad
 Szb-Qy_p=0,
\]
where $S=A(8Au)^p$. The leading unit lower triangular block has
Schur complement $SzI-W$. Each entry of this enlarged indexed
matrix is generated from its indices and the rational input in
polynomial time; no expanded multiplication matrix is needed. Let $P(z)$ be the lowest nonzero $u$-coefficient
of $R(u,z)$, and let $v_0$ be the least real zero of $R(u_0,z)$.
The exact reference offset is
\[
 e_F=\text{the unique real zero of }P\text{ in }(v_0-\rho,v_0+\rho).
\]
Indeed, as $u$ tends to positive infinity the tilt has $7^n$ simple
critical points with distinct values
$-7\sum_i2^{24i}\zeta_i$, where each $\zeta_i$ is a seventh root of
unity. Thus the discriminant resultant is not identically zero.
Explicit degree and height bounds exclude all nonzero discriminant roots
below $u_0$ and separate distinct roots of $P$ by more than $2^{-B^5}$.
At $u_0$ a real critical value comes from an actual real point (otherwise
its distinct conjugate has the same value), so the least real zero is
the actual coercive minimum. The perturbation minima converge to the
original infimum; the coefficient bounds place them within $\rho$ of a
unique root of $P$ on the whole connected interval $(0,u_0]$. This root
is the original infimum even if it is not attained. The full determinant,
discriminant and finite-scale estimates are in
\cite[pp. 783--788]{proofcollection}.

Both descriptors are constructed from the rational reference and do not
depend on the two marker formulas. Substituting them into the preceding
two affine tables gives exact positive losses; the positive marker tails
ensure strict positivity. This arithmetic description changes neither
the target nor the set of admissible fits, so all rank, attainment and
literal-output guarantees of the original common construction persist.
The complete same-source synthesis is in \cite[pp. 693--694]{proofcollection}.
\end{proof}

\begin{corollary}[Certified approximation of the exact value]
\label{cor:value-scheme}
For each fixed integer $b\ge2$, the family in
Theorem~\ref{thm:unified-independent} can be constructed once so that,
given the structured data of bit length $S$, a field and admissible budget,
and a requested bit count $p\ge0$, rational bounds $l\le E_j^F\le h$
with $h-l\le2^{-p}\min(1,E_j^F)$ can be computed in
$\operatorname{poly}(S,p)\exp(O(p^{1/b}))$ bit operations.
The scheme does not return a decomposition or reconstructed array.
\end{corollary}
\begin{proof}
Write the exact table as $E=R_F(j)+e_F$, with positive rational marker
baseline $R_F(j)$ and $0\le e_F\le B_0t^2$ from the Taylor anchor.
For $L$ the larger of the two reference real variable counts, choose $t$
once with all previous strict scale requirements and
$B_0t^2\le 2^{-L^b}\min(1,\min_{F,j}R_F(j))$.
This costs polynomially many bits for fixed $b$.
The rational interval suffices for $p\le L^b$. Otherwise use the
unperturbed linear-term-free degree-eight coercive perturbation of the
actual degree-six residual polynomial. For a rational threshold $q$,
the eventual Hermite trace signatures for $v(q-G_F)-\sum_i x_i^8$
and its square sum to a positive integer exactly when $q>e_F$.
All quotient reductions have bounded total degree and $7^L$ standard
monomials; determinant interpolation and eventual real-root sign
variation compute this predicate in $\exp(O(L))\operatorname{poly}(S,p)$
bit operations. Bisect the initial rational interval.
Since the expensive regime has $L<p^{1/b}$, the claimed time follows.
Full sign, equality-at-threshold, and bit-complexity estimates are in
\cite[pp. 702, 789--793]{proofcollection}. This is polynomial in inverse
tolerance; the stated upper bound does not establish polynomial time
in the number $p$ of requested bits; it
does not assert a recognition algorithm for arbitrary tensors.
\end{proof}

\begin{theorem}[The full designed incidence core at its true starting rank]
\label{thm:designed-start}
The conclusions of Theorem~\ref{thm:unified-independent} and
Corollary~\ref{cor:value-scheme} hold with a full designed, uncompressed
incidence core $A$ whose true common border rank is $r=r_0+3$, obtained
from the retained hard/easy source $A_0$ by adding three ordinary
optional local samples. No marker columns enter the border-rank
certificate. The actual interval starts at $j=r$ and extends through
$(1+\delta')r$ for an absolute $\delta'>0$. With $k=j-r_0$ and
$B$ the explicit rational designated sample block, the exact tables are
\[
\begin{aligned}
 E_j^\R&=2\|B\|_F^2+n^2[e_\R+\sigma^2(D_L-k)+\sigma_+^2D_H],\\
 E_j^\C&=2\|B\|_F^2+n^2[e_\C+\sigma^2D_L+\sigma_+^2(D_H-k)].
\end{aligned}
\]
For fixed numerical source and input size, both tables and the singular
multiset of the first unfolding are independent of the two attainment
formulas. The two independent attainment choices and hard/easy literal
array choice hold across the whole interval. The exact descriptors and
value approximation scheme are as above.
\end{theorem}
\begin{proof}
Choose three legitimate ordinary unmarked local samples in an existing
growing group, each with fresh private sample coordinate and a fixed
rational linear expression in the original row basis. In the actual
reverse incidence motion, append this fixed expression to the row
factors' last coordinates. The matching sample factor has the compensating
opposite group component, so the row and sample contributions cancel
exactly in the new reference columns, leaving the required private
sample direction. The added sample-label and row-label stencil entries
are the corresponding ordinary entries of the full uncompressed frame.
Deleting the three designated last coordinates returns exactly $A_0$.
The full upper uses exactly three additional ordinary products; the
three fresh private reference coordinates give the matching last-unfolding
lower $r_0+3$. This is the actual designed source, not an arbitrary
externally specified smaller tensor.

Choose rational $n,c>0$ with $n^2-c^2=2$ and large $n$, and include opposite
sample responses $A_0+B,A_0-B$ together with the scaled retained source
and Taylor reference. Their first-unfolding covariance is exactly the
retained reference covariance scaled by $n^2$ plus $2BB^*$.
A low-price truncated Hankel block has a single exact rank-one line but
arbitrarily many limiting independent product directions; a high-price
realified Hankel block has two conjugate exact product lines over $\C$,
none available as pure high products over $\R$. The Boolean marker banks
supply additional exact directions precisely when the associated formula
is satisfiable. The fixed padding keeps dimensions and projection spectra
independent of the formulas. All budgets have $k\ge3$, so absent Boolean
directions cannot realize the required $k$ products.

For the exact lower estimate use the actual product-span projection,
not an additivity assumption for rank. Normalize each Hankel product at
its pivot and parametrize its nearby factors holomorphically. Nested
divided differences of entire clusters retain reciprocal-tame conorm
even when the nodes coalesce, by contour estimates rather than inverse
node separation. A physical last-coordinate map kills $k$ original
marker products, fixing the retained source and charging its old-block
leakage quadratically. In the real case, the mixed high--low factor
coordinates are bounded in norm by the square root of the off-block
trace, uniformly on the complexified analytic contour. Their paired
high contribution is therefore proportional to the trace, and divided
differences preserve this estimate for arbitrary clusters. The resulting
strict trace penalties force all equality directions into the designated
low bank for $\R$ and high bank for $\C$. This proves the displayed
exact tables and the two independent attainment decisions.
Restriction to the actual retained $cA_0$ block gives the exponential
array lower bound in the hard branch; the known rational truncated
Taylor list and fixed marker padding give the factor-two upper in the
easy branch. The reference is still the actual rational $r_0$-length
problem, so the exact finite selector and the small-anchor numerical
scheme apply, with the added nonnegative rational sample baseline.
The full source compatibility, cluster, leakage and quantitative
estimates are in \cite[pp. 695--701]{proofcollection}.
\end{proof}

\begin{corollary}[Preserving the pre-existing incidence source]
\label{cor:preserve-actual-source}
The earlier actual uncompressed hard/easy incidence source itself,
with its original full common true border rank, may be used as $A$ in
Theorem~\ref{thm:designed-start}. Neither new sample rank nor marker rank
is needed. The surplus remains an absolute positive proportion, possibly
with a smaller absolute constant.
\end{corollary}
\begin{proof}
Select three \emph{existing} unmarked ordinary local samples in a
growing group of the original uncompressed deterministic incidence frame.
The original group contains $41a$ local samples and its robust
interpolation uses any $40a$; the ordinary and modified sample sets
contain $20a$ and $21a$ respectively. Shrink the absolute surplus fraction
so the total omissions, including the three designated samples, are
at most $a$. All marked and link samples, gate data and existing group
bases remain intact. The shortened row-label stencils are independent
on the retained ordinary sample coordinates outside the selected
sample-unit labels, by the original full-spark interpolation. Thus the
actual finite-frame rank, transverse product recovery, tangent rigidity
and uniform hard-onset estimates apply to the restricted source of rank
$r_0=r-3$. The reverse motion restricts by deleting exactly the three
sample directions, and the anchor first jet and no-cancellation argument
are unchanged in the retained coordinates. The exact sample block
$B=A-A_0$ contains the reference column, all row-label stencil entries
and the fresh sample-label entries on each designated last coordinate.
In the normalized reverse motion the corresponding first factors are
$e_b^{\rm label}+d_g/\lambda$ and
$e_a^{\rm label}+k_a-d_g/\lambda$; the pole cancellation leaves
$k_a\otimes v_a$ together with precisely the row and sample label
stencils. All those entries lie on the designated last-coordinate
support. The covariance identity and leakage argument of the preceding
theorem therefore apply to the literal pre-existing full source $A$.
The actual restricted hard/cheap estimates, rank counts and complete
source comparison are in \cite[pp. 703--705]{proofcollection}.
No preservation is asserted for arbitrary external or compressed cores.
\end{proof}

\section{A polynomial-time evaluator for the complete construction}\label{sec:capstone-evaluator}

The positive result below concerns the special fixed-reference family, not arbitrary value-hardness instances. Write $r_0=r-3$ for the retained reference length preceding the three-sample covariance correction. In this section the input is a fixed member of a deliberately designed incidence family. No change of its tensor entries, fitting budget, or marker parameters is made when additional accuracy is requested.

\begin{proof}[Proof of Theorem~\ref{thm:complete-evaluator}]
The proof uses two arithmetic banks in one fixed ordinary gate diagram. Their responsibilities are different: the first supplies the positive-surplus numerical lower bound, and the second supplies an exponentially long interval of certified value precision. The dense bank need not admit numerical rank-tolerant recovery at positive surplus. Details of the complete ordinary-gate transfer, the normalized power calculation and the reference construction are in the technical proof supplement, \emph{Dense hidden precision and the uniform evaluator} \cite[pp. 900--909]{proofcollection}. In particular, pp.~904--909 give the revised ordinary gate extension, including the guard on the two zero-base variables.

\paragraph{The hard lower and the hidden scale.}
Keep the actual diagonal tolerant computation with public scalars $a,b,s,z,\lambda$. Impose
\[
 b^2=a^2b,\qquad \lambda=s^p,\qquad
 x_0=s(a-b)/8,\qquad sx_{i+1}=x_i^2,\qquad
 s(s-b)=z x_N,
\]
in addition to the usual Boolean tests scaled by $b$. The integer $p\ge3$ is a polynomially bounded power of two; its repeated squares are packed in a diagonal register. Choose the hidden dense register of side $d$, with the ordinary physical side and reference rank both $\Theta(d)$ and enough room for the smaller diagonal computation. The fixed menu, bounded incidence and absolute proportional rank tolerance are preserved.

For any actual admissible fit of the core at norm error $\varepsilon$ within the prescribed onset, the geometric and diagonal recovery gives nonzero $\lambda$, public tags bounded by $B\varepsilon$, primitive residuals at most $B\varepsilon|\lambda|$, and mass at least $1/(B|\lambda|)$; here and below $B=2^{\operatorname{poly}(d)}$. The packed squarings imply $|\lambda|\asymp|s|^p$, in particular $s\ne0$. With $q=(a-b)/8$ and $y_i=x_i/s$, contraction of squaring on the disk of radius $1/4$ yields
\[
 \big|s-b-zq^{2^N}\big|\le B\varepsilon|s|.
\]
If the output predicate is false, the scaled Boolean tests give $|b|^2\le B\varepsilon|\lambda|$. Thus $|b|/|s|$ is small and can be absorbed in the preceding inequality. Since $|z|\le B\varepsilon$, we obtain $|s|\le 2B\varepsilon(B\varepsilon)^{2^N}$. The contracted integer-minor argument of the literal-array theorem then gives exponential output at every permitted surplus budget. This part needs no recovery of the dense bank.

\paragraph{The dense bank and ordinary reference attainment.}
Use the weighted matrix power register, which implements $d^2-1$ successive squarings with a fixed number of ordinary matrix gate types on side $O(d)$. Its inner scale is $u=s^2$. If $H_{\rm first}$ and $H_{\rm last}$ are the raw first and last diagonal entries, impose the scalar reads
\[
 16a^2 H_{\rm first}=u(a^2-b),\qquad
 a H_{\rm last}=u z .
\]
The strip comparisons have two unprimed zero-base slack banks; impose the extra guards $E=sZ_E$, $F=sZ_F$ on these banks only. All fixed frame matrices, masks, shifts and weights are implemented by the bounded ordinary matrix gates in the proof supplement. Choose $p$ larger than the polynomial reserve required by their cleared powers and normalized divisions.

At the exact reference length there is zero geometric rank loss \emph{before} calibration. The ordinary matrix gate equations have norm residual $O(B\varepsilon|\lambda|)$ on the actual recovered matrices. The near-base ordinary diagonal, forward shift and reverse shift can consequently be straightened with bounded changes of coordinates: the simple eigenvalue gaps, adjacent shift weights and endpoint pin fix the reference frame to this precision. The directly duplicated scalar tape in this ordinary frame eliminates the need for any rank-tolerant trace comparison at a vanishing scale.

Suppose a near-minimizing sequence at the reference length had $s\to0$ while its visible $|a|$ stayed bounded away from zero. The reserve in $p$ makes all errors in the normalized weighted copy and successor equations tend to zero. The extra strip guard supplies the required slack decay; the other raw operands are bounded. The final normalized entry is bounded by the second scalar read. If the maximum modulus of normalized entries diverged, the unique central term of a strip comparison would locate an interior maximum, with its two central copies asymptotically equal to it. Its square in the successor equation dominates all other terms, which contain extra powers of $u$, contradicting maximality. The final cell cannot be this maximum. Thus normalized entries remain bounded and their limits obey exact scalar squaring.

Write $Q_d=2^{d^2-1}$. In a convergent subsequence with public limits $a_*,b_*,z_*$, we obtain
\[
 \frac{z_*}{a_*}
   =\left(\frac{1-b_*/a_*^2}{16}\right)^{Q_d}.
\]
The selector has $b_*=0$ or $b_*=a_*^2$. The first choice makes $z_*$ nonzero, the second makes it zero. Neither is compatible with the limiting scalar relation $-b_*=z_*((a_*-b_*)/8)^{2^N}$ and the small nonzero anchored $a_*$. Hence the hidden scale stays bounded away from zero on a fixed reference minimizing sequence. The original matched-label Schur estimate bounds every normalized summand on that sequence, giving actual compact attainment over either field. This argument uses complex moduli, not real positivity.

\paragraph{A polynomial-bit comparison plane.}
Put $w_0=16^{-Q_d}$. The exact dense power register with normalized seed $1/16$ has analytic output $w(u)=w_0+O(B|u|^2)$; the central copy equations and triangular unit pivots give a reciprocal-tame analytic disk. The hard upper motion with $a=v$, $b=0$ chooses
\[
 s=v(v/8)^{2^N}w(s^2),\qquad z=v w(s^2).
\]
This scalar implicit equation is a contraction on the small disk about zero, with $s\ne0$ for small nonzero $v$. All other hidden raw values and the moving weighted registers differ from their inactive values by $O(Bw_0)$. In the easy branch choose $b=s=v^2$, $z=0$ and the satisfying scaled assignment. Its dense seed is zero and $\lambda=v^{2p}$; the fixed polynomial-order Taylor truncation of its regularized factors gives polynomial-bit lists.

In the rational comparison motion leave $a=v$ but set all hidden tags and wires to zero and the dense register to its inactive bases. Every raw gate is satisfied, with $\lambda=0$. Evaluate the pole-free \emph{reconstructed-array} formula, not a pole-bearing list. This gives an explicit rational array of polynomial bit size. Its selected independent paired columns span a rational plane with projector $P_f(v)$. The actual hard upper span has projector $P_h(v)$ with
\[
                    \|P_h(v)-P_f(v)\|_F\le B w_0 .
\]
The comparison array is not asserted to be an ordinary short fit. The derivative $D$ used below is the rational comparison first jet with any necessary projection-graph correction $D_Q=K_f A$; this correction and the difference from the true hard first jet are $O(Bw_0)$. Here $A$ is the retained reference core, $K_f$ the derivative of its comparison plane, $D_Q=(I-P_0)D$, and $P_0$ the base slice-space projector. The physical public-tag derivative reads $D$ as $1+O(Bw_0)$.

Fix a sufficiently small positive polynomial-bit rational $\alpha$, put $c=\alpha^2$, and fix a small dyadic $t>0$ once. With $P=P_f(t/(1+c))$, define
\[
 \begin{split}
 B_P&=P(A+tP_0D),\\
 B_Q&=-c(I-P)AA^*P\,(B_PB_P^*|_{\operatorname{ran}P})^{-1}B_P,\\
 C&=[\alpha A\mid B_P+B_Q].
 \end{split}
\]
The inverse is on the fixed-dimensional comparison plane and has tame conorm. All entries are polynomial-bit rational, and $B_P+B_Q=A+tD+O(Bt^2)$. This anchors the visible $a$ away from zero in every near-minimizing reference sequence by the physical linear tag readout and the strongly weighted two-block comparison. The previous compactness argument applies. Since reference attainment has just been established, and the first block cannot itself have an exact ordinary list at the reference length, its squared infimum $e_F$ is strictly positive.

Set $G=CC^*$, $E_*=\operatorname{tr}((I-P)G)$. The identity $(I-P)GP=0$ and a strict reciprocal-tame spectral cut show that $E_*$ is the exact paired matrix floor. It is a polynomial-bit rational computable by rational linear algebra. The true hard upper product span remains within $Bw_0$ of $P$, so projecting $C$ onto that span and using the equal-rank projector identity gives
\[
              0\le e_F-E_*\le B w_0^2 .
\]
The leading term $c\|D_Q\|^2t^2/(1+c)$ gives a reciprocal-tame positive lower bound on $E_*$. Nonvanishing of $D_Q$ follows from the public-tag derivative, which vanishes on perturbations supported entirely in the base paired span.

\paragraph{Strictness of the comparison floor.}
In the inactive comparison configuration the corrected incidences are exact at $\lambda=0$. For each covector $\ell$ on the ordinary reference space $U$, they give the relation
$\sum_b\ell(d_{g(b)})q_b-\sum_a\ell(x_a)q_a=0$
on the fake label matrices $q_b=v_b\otimes(Y[b,:],0)$ and $q_a=v_a\otimes e_a$. The row directions span $U$, so there are $\dim U$ independent relations. Every private sample slice is proportional to a label slice, and the remaining ordinary slices number $\dim U$. The fake entire unfolding consequently has rank at most $r_0$; its fixed minor persists, so its span is exactly the selected plane. Its label lines span a proper subspace of that plane. The quantitative original one-product proximity places every product of the comparison plane in a labelled chart. On that chart projection of the nonradial derivative off the base plane has a reciprocal-tame conorm; it persists uniformly near the comparison plane. Comparing a product with the corresponding fake label by integrating the derivative along their chart chord forces them to be identical. Therefore the comparison plane is not product-generated. Attainment of the actual reference minimum and uniqueness of the matrix floor now give strict $e_F>E_*$ for \emph{every} output-predicate input, independently of its hard or easy status \cite[pp. 912--914]{proofcollection}.

\paragraph{The precision crossover.}
For all requested $b\le 2^{d^2-1}$ the explicit rational $E_*$ already gives the certified relative accuracy, by the last bound. For larger $b$, solve the ordinary real existential comparison for the actual reference squared loss. Complex factors are realified. This is \emph{one} polynomial inequality of degree at most six in $O(d^2)$ real factor coordinates. The fixed-degree, fixed-number-of-polynomials existential algorithm \cite{bpr} has bit complexity $2^{O(d^2)}\operatorname{poly}(b+\text{input length})$. Above the crossover that exponential factor is polynomial in the requested precision itself. Binary search relative to the positive known floor gives the required mantissa. Thus both accuracy regimes have a uniform polynomial bit bound for one fixed reference. The same crossover decides the \emph{exact} order relative to a rational threshold $q$. If $q\le E_*$ then $e_F>q$ by strictness. If $q>E_*$ and its printed bit length is at most $2^{d^2-1}$, the nonzero rational difference $q-E_*$ is separated from zero by the product of its and $E_*$'s denominators; it is strictly larger than the certified interval width. Thus $q>e_F$. At greater threshold bit length, the two ordinary existential comparisons with strict and non-strict inequality distinguish all three order relations, including equality, within polynomial time in that length. Neither a gigantic threshold printed into the input tensor nor a polynomial-bit rational error is required. For an identically zero polynomial query return zero. For a nonzero dense polynomial query $R(X)$, extract all factors $X-E_*$ by exact rational synthetic division (or use the corresponding full affine floor). These factors are strictly positive at the true error. The remaining polynomial has nonzero rational evaluation at the floor. Its denominator bound and the derivative bound on the certified interval are $2^{\operatorname{poly}(L+\text{input length})}$ for explicit query length $L$. Thus for $L\le 2^{c_1d^2}$ with sufficiently small absolute $c_1>0$, its sign cannot change over the interval and is computed at the rational floor. For larger queries, the single-free-variable existential elimination of the actual reference loss yields a univariate algebraic description of its attained boundary in $2^{O(d^2)}$ time and size, up to polynomial factors in the input length. This is again polynomial in the explicit query length. Exact univariate root isolation and polynomial gcd determine the sign, including zero. Comparing a real algebraic threshold's isolating interval and defining polynomial gives the stated algebraic order test. This does not cover succinct circuit encodings or arbitrary joint predicates in multiple unknown optima. These comparison claims are specific to the constructed family; the exact crossover proofs appear in \cite[pp. 912--916]{proofcollection}.

Use the previously proved three-existing-sample covariance reduction, with its $\alpha$-weight adjustment, and the two-price Hankel marker construction. All original gate tests are retained. These yield the full original-core starting rank and the exact affine tables with independent field-specific attainment predicates; the short easy list and the hard literal-array projection are unchanged. The known rational offsets and multipliers transfer the evaluator to every stated budget. The exact canonical algebraic rule for the reference remains valid.
\end{proof}

\begin{corollary}[Arithmetic resource of the exact value]\label{cor:capstone-value-height}
For every input of Theorem~\ref{thm:complete-evaluator}, let $K=\Q(E_{j,F})$ and let $h$ denote absolute logarithmic Weil height. For both fields and every permitted budget,
\[
 [K:\Q]\big(h(E_{j,F})+\operatorname{poly}(\text{input length})\big)
                 \ge 2^{\Omega(r^2)} .
\]
In particular, if the exact squared value is rational, its literal binary height is exponential in $r^2$, despite efficient approximation to every requested precision.
\end{corollary}
\begin{proof}
At the retained reference budget, the strictness argument in the proof of Theorem~\ref{thm:complete-evaluator} applies independently of the output predicate. Thus the exponentially small bound on $e_F-E_*$ is strict. The height inequality and the product formula give
\[
 -\log|e_F-E_*|\le[\Q(e_F):\Q]\big(h(e_F)+h(E_*)+\log2\big).
\]
The left side is at least a constant times $2^{d^2}$, and $h(E_*)$ is polynomial. Since $r=\Theta(d)$, this proves the reference claim. The exact affine budget corrections have polynomial-bit rational coefficients and nonzero scale, so the same field degree and the stated height inequality transfer to the full error tables. This is a resource lower for the exact scalar value, not a lower on the time to approximate it. The underlying proof is in the supplement, \emph{Strict matrix floor, exact threshold ordering and exact-value arithmetic resources} \cite[pp. 910--916]{proofcollection}.
\end{proof}

\begin{corollary}[The intrinsic comparison gap]\label{cor:capstone-gap}
For the construction of Theorem~\ref{thm:complete-evaluator}, let $e_F$ be its attained retained-reference squared error and let $E_*$ be the rational matrix floor in its proof. Put $w_0=16^{-2^{d^2-1}}$. In either field, for every output-predicate input,
\[
 B^{-1}w_0^2\le e_F-E_*\le B w_0^2,
 \qquad B=2^{\operatorname{poly}(d)} .
\]
In particular $\log_2(1/(e_F-E_*))=8\cdot2^{d^2-1}+O(\operatorname{poly}(d))$. The same estimate up to tame factors holds for the difference between each full affine error and its corresponding rational comparison floor, throughout the original proportional interval and independently of attainment.
\end{corollary}
\begin{proof}
Let $W$ be an actual minimizing paired span of the retained reference, with projector $P_W$, and $P_f$ its rational comparison projector. The selected singular floor and the small upper bound force $\dim W=r_0$. With spectral gap $\gamma\ge B^{-1}$, the covariance block identity gives
\[
 e_F-E_*\ge(\gamma/2)\|P_W-P_f\|_F^2.
\]
Write $\eta=\|P_W-P_f\|_F$. The previously established upper bound implies $\eta\le Bw_0$. The same fixed-pivot tangent chord estimate used for strictness matches every actual product of a basis of $W$ to its comparison label within $B\eta$. The original local graph readout uses fixed tame pivots; comparing these label data with the exact comparison incidences gives the pre-calibration traces
$|a-v|\le B\eta$ and $|b|+|s|+|z|\le B\eta$, where $v=t/(1+\alpha^2)$ is bounded away from zero at reciprocal-tame scale.

Project the original retained core to $W$ to obtain the actual reference-length norm-only gate equations. The reserve in $p$ and the guarded strips make the normalized dense residuals at most $B|s|$; the maximum-modulus argument bounds the normalized states uniformly because the final read $z/a$ is small. The seed differs from $1/16$ by at most $B\eta$. Scalar contraction along the central successor equations then gives $|z/a-w_0|\le B\eta$. Since $z/a=O(B\eta)$, this forces $\eta\ge B^{-1}w_0$. The spectral gap proves the lower bound. The exact rational affine corrections preserve it with tame constants. See the technical supplement, \emph{Matching comparison-floor excess} \cite[pp. 918--920]{proofcollection}.
\end{proof}

\begin{corollary}[Exact output versus fixed-relative output]\label{cor:capstone-exact-relative}
Even on the easy branch of Theorem~\ref{thm:complete-evaluator}, where a polynomial-bit rational list achieves factor-two relative squared loss, every exact attained rational or Gaussian-rational reconstructed array or product list, if it exists, must have exponentially many printed bits in $r^2$. More generally, for an attained algebraic array (or list) in an embedded number field $K$ of degree $D$ with maximum logarithmic coordinate height $H$, one has
\[
 D\big(H+\operatorname{poly}(\text{input length})\big)\ge 2^{\Omega(r^2)}
\]
over the reals or a conjugation-stable complex field; for an arbitrary embedded complex field the same lower holds with $D^2$ in place of $D$. These statements concern exact attained optima, at every budget and for each field with its attainment predicate true.
\end{corollary}
\begin{proof}
The squared loss of an exact attaining array is its actual scalar optimum. For a rational or Gaussian-rational print, this loss is rational and has logarithmic height polynomial in the printed entry heights and the target input length, by exact finite tensor arithmetic. The preceding arithmetic resource corollary forces an exponential print. A product list of polynomial-bit height would reconstruct an array with polynomial-bit height, so the same conclusion holds for lists. For algebraic entries the real loss belongs to $K$, and the complex squared loss to the compositum $K\overline K$, of degree at most $D^2$ (at most $D$ under conjugation stability). The same height inequalities and the exact scalar degree--height lower prove the assertion, absorbing polynomial factors in the exponential constants. This does not assert a rational optimizer exists or that field degree alone is exponential. See the supplement, \emph{Exact versus relative optimizer resources} \cite[p. 917]{proofcollection}.
\end{proof}

\section{Exact comparison and attainment without a supplied optimum}
\label{sec:unknown-comparison}
The exact infimum problem and the existence of a minimizing list are different computational problems. We first give a comparison classification that does not require a rational optimal value, an attainment promise, or a numerical gap. Throughout this section the tensor is explicitly represented with rational entries, and all reductions are deterministic polynomial-time many-one reductions. Write $\mathrm{D}_{\exists\mathbb R}$ for the difference class of $\exists\mathbb R$.

\begin{theorem}[Exact error thresholds and supplied-value attainment]
\label{thm:exact-error-comparisons}
For either $F=\R$ or $F=\C$, deciding $E_j^F(T)<e$ or $E_j^F(T)\le e$ is $\exists\mathbb R$-complete; the reverse strict and weak comparisons are $\mathrm{co}\exists\mathbb R$-complete. Equality $E_j^F(T)=e$ is $\mathrm{D}_{\exists\mathbb R}$-complete. Here $j$ is arbitrary and $e$ rational, and no attainment is assumed. Hardness holds for integer three-factor tensors already at rank one. Moreover, when a supplied positive rational $e$ is promised to equal the true infimum, attainment is $\exists\mathbb R$-complete, already for the same integer tensor in both fields at budget two.
\end{theorem}

\begin{proof}[Proof outline]
The polynomial loss $p(x)$ in the product-list coordinates has real degree at most six, also after separating the real and imaginary parts in the complex case. The strict inequality is existential. For the weak inequality, the two semialgebraic sets
\[
 \{(x,p(x)):x\in\R^n\},\qquad
 \R^n\times(-\infty,e]
\]
have distance zero exactly when $\inf p\le e$. The semialgebraic zero-distance problem is in $\exists\mathbb R$. This argument does not replace the infimum by a minimum, and also works when the threshold is specified by an arithmetic circuit with existentially enforced gate values. A surplus budget exceeding the elementary coordinate-product bound can be capped at that bound. Complementation and intersection give the upper classes for the other comparisons.

The rank-one homogeneous reward construction gives strict and weak hardness with rational Gram coefficients: a real feasible normalized assignment gives positive reward, and a tiny internally generated terminal reward and its relative residual bound rule out false strict positives. The physical direct sum of rank-one blocks has optimal capture equal to the maximum of their captures; this supplies the two independent signs for equality hardness. For attainment under a promised true value, a rank-two construction has an actual minimizing plane if the real existential system is feasible and a coalescing-product tangent plane otherwise. A rational swap block gives the same positive integer infimum in both cases; at equality the physical trace and projection constraints recover the real assignment even from a complex plane. These constructions and the exact sign tests are proved in the Technical Proof Supplement, \emph{Exact error comparisons} and \emph{Supplied true-infimum attainment} \cite[pp. 799--805]{proofcollection}.
\end{proof}

For an arbitrary rational polynomial $p$, put $I(p)=\inf_{x\in\R^n}p(x)$, permitting $-\infty$. An instance of polynomial-infimum comparison consists of two explicitly given polynomials and asks whether $I(p)\le I(q)$. Exponents may be encoded in binary. This is a standard optimization comparison task, not an existential feasibility promise. It provides the natural exact comparison problem for unknown-optimum attainment.

\begin{theorem}[Natural comparison completeness]
\label{thm:natural-comparison-complete}
The following problems are polynomial-time many-one equivalent:
\begin{enumerate}
\item comparison of the extended-real infima of arbitrary rational polynomials on Euclidean spaces;
\item comparison $\inf p\le\inf q$ for nonnegative rational polynomials, with the first polynomial coercive (and hence with a minimum);
\item comparison of the maxima of two real homogeneous rational quartics on their respective unit spheres;
\item deciding whether $E_j^F(T)$ is attained, with the true infimum not supplied, for $F=\R$;
\item the same attainment problem for $F=\C$.
\end{enumerate}
For the two attainment lower reductions the same integer three-factor tensor works, already at $j=2$, and equality of the compared values gives attainment over both fields. In particular, both unknown-optimum attainment problems are $\mathrm P^{\exists\mathbb R}$-hard and belong to $\exists\forall\mathbb R\cap\forall\exists\mathbb R$. The equivalence does not identify this natural comparison problem with any of these named classes.
\end{theorem}

\begin{proof}[Proof outline]
We describe the three ingredients, including how arbitrarily small value separations and equality are handled without writing doubly exponentially long rational numbers.

\emph{Reduction to a compact quartic comparison.}
Clear denominators by a common positive integer. Let $H$ bound the coefficient $\ell^1$ norms and $d$ bound the degrees. For either input polynomial $p$, choose an even integer $e>d+1$ with $e\le d+3$ and minimize
\[
 p(x)+\eta\sum_i x_i^e
\]
for $\eta>0$. The value $v(\eta)$ is continuous for $\eta>0$ and decreases to $I(p)$ as $\eta\downarrow0$. At a minimizer the stationarity relations replace each $x_i^{e-1}$ by $-\partial_i p/(e\eta)$, strictly lowering total degree. Multiplication by the regularized objective on box monomials with exponents less than $e-1$ therefore gives a Laurent matrix of size $(e-1)^n$. Its characteristic determinant, cleared of denominators and common powers of $\eta$, gives a nonzero polynomial $Q(\eta,z)$ with
\[
 Q(\eta,v(\eta))=0,\qquad Q(0,z)\not\equiv0.
\]
The determinant need not be expanded. Degree and coefficient-norm bounds are computed from the reduction length and a column-sum bound, using integers of polynomial binary length. Each finite limit is a root of $Q(0,z)$. The integer discriminant of the squarefree part of the two limit polynomials gives a lower bound $2^{-K}$ on distinct roots, with $K$ specified by a polynomial-length binary integer. For sufficiently small $\eta$ the continuous bounded value branch remains in the root disk about its own limit. Explicit regularized-minimizer bounds give a common box of radius
$R=2^{2^{P_R}}$ whose minima differ from their finite infima by at most $\Gamma/1000$, where $\Gamma=2^{-2^{P_\Gamma}}\ll 2^{-K}$. Both exponents $P_R,P_\Gamma$ are polynomially bounded in the input length. All scales are generated by short squaring chains, not printed as huge constants.

Put $t=R^{-1}$ and $B=8(H+1)$. On the real unit cube use the bounded scores
\[
 S_p(y)=1-\frac{t^d p(y/t)}B+\frac{t^d\Gamma}{2B},
 \qquad S_q(y)=1-\frac{t^d q(y/t)}B.
\]
These are evaluable by acyclic quadratic gates using binary powering. If both infima are finite, their exact cube maxima have the strict order encoding $I(p)\le I(q)$, including equality, with separation at least $\mu/3$, where $\mu=t^d\Gamma/B$. For an unbounded-below polynomial, choose an internally represented $B_0$ beyond the root bound of $Q(0,z)$. The regularized branch is below $-B_0$ for the chosen small $\eta$: it cannot cross that value because $Q(\eta,-B_0)$ stays nonzero. Clamp the scaled cube minimum below at $-t^d B_0$ using the two square-slack inequalities. Finite infima are unaffected, and two unbounded infima have the same clamped value. The clamp retains the same strict comparison rule and bounded quadratic gate description.

A direct fixed penalty on the gate residuals would not suffice for the doubly small score gap. Instead take \emph{two} independent repeated-squaring chains with terminal $A=8^{-2^L}$ and actual terminal variables $z,w$; add a gate $v=wS$. Homogenize all gate and cube equations by a pivot $u_0$, add the trace guard $\|u\|^2-Cu_0^2$, and let $h_i$ denote the resulting quadratic residuals. Use the genuine homogeneous quartic on the sphere
\[
 \mathcal Q(u)=-\sum_i h_i(u)^2+\epsilon^2 u_z^2u_v^2 .
\]
Here $C$ is a polynomial-bit upper normalization bound and $\epsilon$ a reciprocal polynomial-bit rational. Exact assignments give the common scalar factor $K_*S^2$, where $K_*=\epsilon^2 A^4/C^2$. At any nonnegative payoff every residual is bounded by the reward amplitude. The trace guard forces a nonzero pivot, and in raw coordinates each residual is $O(\epsilon |zv|)$. The first chain gives $|z-A|\le 2O(\epsilon |zv|)$, the $v$ gate bounds $|v|$ by a controlled multiple of $|w|$, and the second chain then bounds $|w-A|$. Feeding these bounds back makes both relative terminal errors $O(A)$ and raw residuals $O(A^2)$, not merely a constant fraction of one terminal. Induction through the bounded acyclic gates gives
\[
 K_*s^2\le \max_{\|u\|=1}\mathcal Q(u)
 \le K_*(s^2+\mu/100),
\]
where $s$ is the exact normalized cube score maximum. A polynomial choice of $L$ makes the error smaller than $\mu/100$ by binary exponent comparison. The two quartic maxima have exactly the desired strict order. The complete bounds, including the one-sided residual estimate for the clamp, are in the Technical Proof Supplement, \emph{Natural value comparison} \cite[pp. 886--890]{proofcollection}.

\emph{Quartic comparison as physical rank-two attainment.}
Represent the two quartics by real symmetric matrix quadratic forms on rank-one projector coordinates. Add a common positive semidefinite shift and a tag coordinate; the soft trace-tag penalty changes a sphere maximum $m\ge0$ by the same strictly increasing function on both sides,
\[
 m\longmapsto
 \max_{0\le z\le1}\big[(1-z)^2m-W(2-3z)^2\big]+\Lambda.
\]
Indeed a maximizer cannot have $z=1$, so increasing $m$ increases the maximum strictly. Place two low copies and one high copy in disjoint physical blocks. A rank-two paired product plane obtains the low maximum by two actual rank-one projectors; its high counterpart obtains the high maximum in the closure by a tangent plane. The high symmetric block has the form
$\left[\begin{smallmatrix}A&B\\B&0\end{smallmatrix}\right]$, with the numerical capture against the orthogonal swap. The trace deficit controls distance to a real rank-two projector, also for complex products. The exact rank-two pencil identities force the normal correction to be quadratic in the support-angle displacement. The soft penalty excludes rank two concentrated in a single low copy; in the split low case both actual product lines concentrate on distinct copies, and separate phase normalization gives the real projector reward up to a constant times the trace deficit. Thus a small positive reward coefficient cannot overcome the missing capture. The closure optimum is the larger transformed maximum, and its actual attainment is exactly the low-greater-or-equal case. The integer realization, including the complex isotropic and coalescing-plane cases, is given in the Technical Proof Supplement, \emph{Both-field quartic comparator} \cite[pp. 876--882]{proofcollection}.

\emph{Reverse comparison.}
For an arbitrary tensor loss polynomial $p$, if the infimum is attained, it has a minimizer in a box of effective doubly exponential coordinate radius. One proof uses stationary regularization and an annihilating determinant as above; the relevant real-root bounds have polynomial-length exponent descriptions. Encode a sufficiently large ball by a squaring-chain radius and a quadratic slack. For $R=2^{2^P}$, use the actual polynomial
\[
 q=p(x)+(r_0-2)^2+\sum_{i<P}(r_{i+1}-r_i^2)^2
       +(\|x\|^2+z^2-nr_P^2)^2.
\]
Each sublevel bounds first $r_0$, then all subsequent $r_i$, and then $x,z$, so $q$ is coercive without an additional penalty. At a bounded optimizer of $p$ all new squares can vanish. Thus $\min q\ge\inf p$ with equality if and only if $p$ attains its infimum. Thus attainment reduces to $\min q\le\inf p$. The separate real-hierarchy upper bound follows from comparing a bounded optimizing witness with every list, and conversely demanding bounded responding witnesses for every unbounded competitor; compactness supplies a minimizer in the latter formulation. The adaptive transcript quartic encoding with lexicographic internally generated terminal rewards gives the $\mathrm P^{\exists\mathbb R}$ lower bound. These are proved in the Technical Proof Supplement, \emph{Unknown attainment upper comparison} and \emph{Adaptive oracle transcript} \cite[pp. 874--875, 883--890]{proofcollection}.
\end{proof}

\paragraph{Representation of the value.}
The separation bound also gives a certified floating relative interval in $\mathrm{FP}^{\exists\mathbb R}$ for arbitrary explicitly encoded tensor inputs. Detect zero by the exact weak threshold. For positive $E_j^F(T)$, stationary elimination gives $E_j^F(T)\ge2^{-2^{\operatorname{poly}(S)}}$ for input size $S$, whereas the zero list gives a singly exponential upper bound. Binary search the exponent, using an existentially enforced repeated-squaring circuit for each threshold, and then search $b$ mantissa bits. This yields a certified interval of ratio at most $1+2^{-b}$ with exponent and mantissa printed in polynomial space and computed in time polynomial in $S+b$ with the oracle. This is a value interval, not an explicit rational linear-size denominator or a minimizing product list.

\section{Uncapped constant-relative reconstructed-array search}
\label{sec:uncapped-relative-search}
We now remove an explicit output-length cap from total-search hardness. The central difference from a capped reduction is that a long hard output cannot be rejected: its own printed length must instead suffice for decoding. We use literal rational or Gaussian rational reconstructed arrays and genuine ordinary rank; no factors are supplied to the decoder.

\begin{theorem}[Uncapped total-search universality]
\label{thm:uncapped-search}
Fix $\rho>1$ and a polynomial-time Boolean verifier with prescribed polynomial witness length, total on the considered inputs. There is a polynomial-time construction of a rational three-factor tensor $T_x$ with a distinguished core $A_x$ of true border rank $r$ over both $\R$ and $\C$, and budget $j=r$, with the following properties.
\begin{enumerate}
\item The positive squared infimum is a supplied rational number and is not attained over either field.
\item Each accepted word gives a literal polynomial-bit rational rank-$r$ fit of squared error at most $\rho E_r^F(T_x)$.
\item From \emph{every} finite literal rational (respectively Gaussian rational) reconstructed array $Y$ of ordinary rank at most $r$ over the selected field and squared error at most $\rho E_r^F(T_x)$, a deterministic decoder obtains an accepted word in time polynomial in the input length and the total printed array length.
\end{enumerate}
There is no cap on the length or height of the output. The reduction is therefore valid for an unrestricted polynomial-time relative-array approximation algorithm, not only for short-output promises.
\end{theorem}

\begin{proof}[Proof outline]
Unroll the total verifier into bounded-occurrence Boolean gates, with a fixed menu of scalar linear and product templates. At a public scalar $s$ encode each wire by $b^2=sb$, each multiplication/AND by $sc=ab$, and the complement and copies by linear equations; enforce the output $s$. Add public $a,\lambda$ and a squaring tape of length $N$:
\[
 x_0=a-s,\qquad x_{i+1}=x_i^2,\qquad \lambda=x_N+s^3.
\]
Choose $N$ at least the witness length and the size of the gate program. The zero base admits an inactive path $a=t,s=0$, $\lambda=t^{2^N}$, and every accepted word admits an active path $a=s=t$, $\lambda=t^3$. Compile the actual bounded gate templates in the original rational calibrated diagonal incidence source. This uses the original physical sampler, fixed probes and actual product-count floor. At exact reference length $r$ no rank-loss allowance is used. The first and last flattening floors certify the true common border rank of the core. Near a core fit, the matched-label estimates give a common nonzero $\lambda$, tame normalized-coefficient bounds $B/|\lambda|$, and raw scalar residuals at most $B\epsilon_0|\lambda|$, for a sufficiently small reciprocal-tame onset $\epsilon_0$.

It remains to explain why this geometric proof can decode a printed array rather than only a presented factor list. Compute the exact rational or Gaussian rational paired slice space $W$ by Gaussian elimination. Its nearby original label charts have a fixed derivative $J_i$ after projection off the old slice space. Quantitative single-product rigidity and the nonradial tangent bound make $J_i$ injective. A fixed left inverse defines the map
\[
 z\longmapsto z-J_i^+P_{W^\perp}F_i(z),
\]
where $F_i$ is the affine rank-one chart with its original pivot normalized. On the specified small chart its derivative has norm at most $1/4$; every actual root is thus recovered by contraction. All $r$ independent paired products have distinct labels and each label occurs, by the same chart injectivity and exact slice count.

The number of required digits is not assumed tame independent of $\lambda$. The actual contraction of the printed core by an integer covector contains a nonzero square minor $\Delta$ satisfying
\[
 0<|\Delta|\le B^r|\lambda|^{cr}.
\]
A literal rational or Gaussian rational array of printed length $H$ has $|\Delta|\ge2^{-\operatorname{poly}(N,H)}$ after clearing its denominators. Consequently the chart precision, including inverse conorms of the paired basis and the normalized first coefficients, requires only $\operatorname{poly}(N,H)$ bits. Round the chart factors to that precision and compute the first coefficients by exact Gram least squares; this gives an actual rational or Gaussian rational rank-$r$ product list close to the printed core, not an approximate list with unknown exact rank. The rank-zero ordinary calibration is constructive: solve the fixed linear cocycle equations using their fixed tame left inverses, correct near-identity gauges by contracting iterations, project to the calibrated diagonal and slot commutants by fixed linear equations, and read the prescribed permutation positions from the digit probes. The original bounded gate readouts now have the stated relative residual simultaneously, with no omitted exceptional row. All operations are polynomial in $N+H$.

If $|s|^2$ exceeds a fixed multiple of the residual bound, round each $b/s$ to a bit; the scaled gate tests force a valid accepted word. Otherwise, or if direct verification of the word fails, the approximate squaring recurrence and terminal identity imply
\[
 |\lambda|\le2\,4^{-2^N}.
\]
Indeed the tape starts in a fixed small disk, the square map is contractive there, and the residual contribution at the terminal is absorbed by its relative factor $B\epsilon_0|\lambda|$. The preceding determinant lower bound then forces $2^N\le\operatorname{poly}(N,H)$. Since the witness length is at most $N$, simply enumerate all possible words and verify them. This fallback is polynomial in the \emph{printed} input and output length, regardless of how large a valid array was printed. It is essential here that the verifier is total; no claim of ordinary polynomial-time brute force on the original instance is made.

For the positive error wrapper append identity-marker slices of weight $\sigma$ in a paired coordinate space of dimension $D$ with $D/(D-r)<\rho$. Projection gives the exact squared infimum $\sigma^2(D-r)$, and equality would require an actual rank-$r$ core, impossible for this source. Choose $\sigma$ small enough that every $\rho$-relative fit projects to a core within the geometric onset. An active path of pole three gives a polynomial-bit core fit and the zero marker output fits within the remaining relative-error margin. This proves the assertion for every literal output, without a cap. The complete actual-source, determinant and deterministic gauge arguments are in the Technical Proof Supplement, \emph{Uncapped exact-reference search} \cite[pp. 891--896]{proofcollection}.
\end{proof}

\begin{corollary}[Both-attained variant]
At the original reference budget $r$, the same total-search reduction can instead require positive actual attainment in both fields and retain (2)--(3) of Theorem~\ref{thm:uncapped-search}. The exact error is $e_F+\sigma^2(K-r)$, where $e_F>0$ is the attained common-span reference loss and $K$ is the padded paired coordinate dimension. The reference loss has a finite algebraic descriptor; it is not asserted to be a supplied rational number or efficiently evaluable.
\end{corollary}
\begin{proof}[Proof outline]
Add the selector $s^2=a^2s$. The cheap path $a=t,s=t^2$ has pole six, and the inactive path $a=t,s=0$ has the same first array jet $D$. Use the paired reference $[\alpha A\mid A+tD]$. The actual public-$a$ readout forces $|a|\ge t/2$ for sufficiently good fits. A sequence with $\lambda\to0$ would give an exact limiting selector and hence $\lambda=a^{2^N}$ or $a^6+(a-a^2)^{2^N}$, neither zero for the forced sufficiently small nonzero $a$, in either field. Tame mass at nonzero $\lambda$ and compactness give an attained positive reference minimum. Appending identity markers and projecting onto the minimizing common span adds exactly $\sigma^2(K-r)$. Choose marker and then reference scales so every relative fit still projects to the original core and the cheap path has relative slack. The exact-reference decoder applies unchanged. This is not independent control of the two attainment bits, nor an attained proportional-surplus theorem. Full details appear in the Technical Proof Supplement, \emph{Uncapped exact-reference search}, attained variant \cite[pp. 895--896]{proofcollection}.
\end{proof}

\begin{theorem}[Uncapped search throughout fixed proportional surplus]
\label{thm:uncapped-surplus-search}
There is an absolute $\delta>0$ such that for every fixed $\rho>1$ and total verifier as above, one polynomial-bit rational tensor $T_x$ has a distinguished actual true-border-rank-$r$ core and satisfies, simultaneously for all $j=r+k$ with $0\le k\le\lfloor\delta r\rfloor$:
\begin{enumerate}
\item $E_j^\R(T_x)=E_j^\C(T_x)=\sum_{i>k}\beta_i^2>0$, for a supplied strictly decreasing dyadic list $(\beta_i)_{i=1}^{\lfloor\delta r\rfloor+1}$; both infima are nonattained.
\item Each accepted word gives a polynomial-bit ordinary rank-at-most-$j$ literal rational array within factor $\rho$ of squared error.
\item Every finite literal rational or Gaussian rational ordinary-rank-at-most-$j$ relative output admits deterministic decoding of an accepted word, in time polynomial in its total printed length and the input length, without factors or a cap.
\end{enumerate}
The extra physical marker coordinates are part of $T_x$; it is the distinguished core, not the entire augmented target, whose true border rank is $r$.
\end{theorem}

\begin{proof}[Proof outline]
Use disjoint one-dimensional marker axes in all three modes, with prices $\beta_i=\beta_1\tau^{i-1}$ for one sufficiently small reciprocal-tame $\tau$. The flattening singular values of the marker blocks are precisely the $\beta_i$, below the core floor. The rank-$j$ flattening lower bound and the limiting core plus its top $k$ markers give the exact tail value; equality forces the core slice space and selected marker lines, which cannot be spanned by $r+k$ actual products. The cheap construction adds the top $k$ markers to the active-path fit.

Compress an arbitrary relative output to the physical core and its top $k$ marker axes. Its error is $O(\tau\beta_k)$, whereas the selected first and last flattening conorms are at least $\beta_k$. The actual paired slice space is therefore close to the combined old space. Each rank-one product is concentrated in a single block; on a core block the old quantitative near-line result applies, while a marker block has its one obvious label. The normal chart derivative on the cross-block coordinates is injective, so the same contraction argument forces exactly one actual product per combined label. This is not an assumption of uniqueness of an arbitrary surplus core decomposition.

Normalize the $k$ actual marker last factors on their marker pivots. Their block on the marker last columns is a near-identity matrix $M$, and the block on core last columns is $C$. Subtract the marker last columns with exact coefficients $M^{-1}C$ before projecting to the core. This kills all marker products \emph{exactly}, irrespective of their unknown first coefficients. The fixed target is unaffected after the other physical projections, and the resulting fit has at most $r$ products and remains within twice the compressed error.

To make this a literal-array algorithm, first use the determinant lower bound on the original printed compressed array, before any hidden-factor elimination. The full normalized last matrix is reduced by the bounded column operation to a block with diagonal entries $M$ and the ordinary core last matrix. Its low-rank approximation has rank at most $k+a+O(1)$, where $a$ is the original sample count; a fixed large independent sublist of paired labels bounds all but an absolute number of first-coefficient directions. The resulting original square contraction has at least $cr$ singular values of size at most $B|\lambda|$ and nonzero determinant, hence again
\[
 |\det B_{\rm print}|\le B^{r+k}|\lambda|^{cr}.
\]
Literal height bounds control $\log(1/|\lambda|)$ polynomially in the printed length. Recover all combined chart factors at polynomial precision by contraction and exact Gram solve, then perform the same last-column elimination on this \emph{computed rational} list. This produces an actual rank-$r$ rational core fit; use the preceding uncapped decoder. If its word is invalid, the internally computed rational core has exponential printed height, which is polynomially bounded by the size of the original output, and thus again pays for exhaustive verification. Every price and precision in the construction has polynomial binary description. Full proofs of these combined-basis, pre-elimination determinant and exact physical elimination estimates are in the Technical Proof Supplement, \emph{Uncapped proportional-surplus search} \cite[pp. 897--899]{proofcollection}.
\end{proof}

Theorems~\ref{thm:natural-comparison-complete} and \ref{thm:uncapped-surplus-search} address two independent aspects of computational ill-posedness. The former is an exact mathematical characterization of arbitrary unknown-optimum attainment, not a numerical approximation gap. The latter is an output-sensitive total-search reduction for literal arrays even at constant relative error and an absolute proportional interval, not membership of unrestricted rank-constrained approximation in TFNP. The attained exact-reference variant and the nonattained full surplus variant are distinct; neither adds an independently programmable attainment switch to the uncapped decoding theorem. In particular, these results do not assert a polynomial-bit rational exact value for the original three-switch reference construction, or an efficient evaluation of its general finite algebraic descriptor.

\section{Consequences, scope and prior work}
Theorem~\ref{thm:complete-evaluator} separates three questions: existence of an attaining product list, literal representation cost of an approximation, and the cost of evaluating its optimum. It is a constructed-family theorem, not a polynomial-time algorithm for arbitrary low-rank tensor approximation. The error table is exact and its positive reference value is attained; only the later independent Boolean switches determine whether the full target attains at each permitted budget.

The companion exact comparison and uncapped search results address different input and representation models; they are not hypotheses of the unified evaluator. The technical supplement also gives the exact arithmetic thresholds, rank-one spectral results, and earlier separate constructions rather than making them a second narrative here.

The failure of attainment for best low-rank approximation is classical~\cite{desilva}; the complexity of tensor rank and optimization is studied in~\cite{hastad,hillar}. Encoding affine systems in tensor rank and exploiting large solutions is prior work~\cite{shitov,ss}; constant-factor ordinary rank hardness is known~\cite{swernofsky}. Ganz~\cite{ganzgap} gives a related recent border-cactus-rank hardness result; this is context, not a theorem invoked in the retained reductions. In contrast, the geometric and arithmetic construction here uses that context to separate attainment, value and explicit output under common certified budgets. Relative-error tensor approximation algorithms~\cite{swz} address general optimization using bicriteria or parameter-dependent methods and conditional runtime lower bounds; our result gives an unconditional printed-array resource obstruction on a carefully constructed family while its scalar optimum has efficient evaluation. The real algebraic elimination algorithm~\cite{bpr} supplies the high-precision comparison step, but the fixed-source certified precision crossover supplies the polynomial bit-time guarantee. The comparison is to explicitly encoded thresholds, not arbitrary succinct algebraic expressions.

The technical proof supplement~\cite{proofcollection} contains complete supporting proof records and exact page indices for calibration, incidence, rank recovery, arithmetic simulation and the dense hidden-precision construction. The real-gap and arithmetic-tester inputs of Stade~\cite{stade} have explicit statements and roles; the accompanying partial Lean audit map records kernel-checked components and remaining obligations. The complete formal proof files and precise verification statement will be shared upon completion. End-to-end verification of this article and its external inputs is not yet completed. No claim of independent human verification is made.

\paragraph{A proof dependency guide.}
The principal proof interfaces are collected here to distinguish the load-bearing estimates from supplementary examples. References point to the exact pages of the accompanying proof volume.
\begin{itemize}
\item \emph{Physical source and numerical margin.} Fixed calibration, common-scale recovery and tolerant arithmetic, including the rank-plus-norm decoder and literal row-bank identities: \cite[pp. 290--291, 338--342, 357--359, 489--504, 921--925]{proofcollection}.
\item \emph{Attained reference and array obstruction.} The deterministic Taylor anchor and the determinant lower bound on the actual reconstructed array, before projection: \cite[pp. 653--661]{proofcollection}.
\item \emph{Uniform budget and independent switches.} The physical two-price marker construction, three-sample correction, full-core starting rank and exact affine tables: \cite[pp. 682--705, 769--793]{proofcollection}.
\item \emph{Scalar value and strictness.} Dense hidden precision and the revised ordinary-gate extension, covariance floor, chord estimate, exact comparator, arithmetic resource and matching gap: \cite[pp. 900--920]{proofcollection}.
\item \emph{Companion decision and search.} Unknown-optimum comparisons and uncapped physical decoding: \cite[pp. 799--813, 874--899]{proofcollection}.
\end{itemize}
The cited results are distinct mathematical interfaces, not independent assumptions that can be chosen separately. The formalization dictionary records which actual component statements have been checked and which source-to-theorem implications remain to be formalized.

\section{Rational exact prices and sharp quadratic-exponent output}\label{sec:rational-capstone}
We now give a different ordinary rational construction with short rational exact prices and sharp quadratic-exponent output complexity. The value-description obstruction of the earlier evaluator family is not asserted here. The theorem uses the pinned incidence source and physical correction of the Capstone Proof Collection~\cite{capstoneproof}. Corollary~\ref{cor:rational-density} develops distributed precision and the subsequent corollaries establish distinct representation and stability bounds. Theorem~\ref{thm:full-deterministic-split} is the deterministic arbitrary-nearfit array endpoint, and Corollary~\ref{cor:adaptive-repair} extends the numerical and representation restrictions on that same encoding. The companion contains the complete quantitative proofs.

\begin{theorem}[Joint rational-price and sharp-output universality]\label{thm:rational-capstone}
Fix $c_*>0$. Given three padded Boolean formulas $\psi,\phi_\R,\phi_\C$ and the admissible arithmetic prescriptions of the incidence construction, there is a deterministic polynomial-time, polynomial-bit real rational three-way tensor $T$ of polynomial physical dimensions. Its specified rational subarray has certified true common border rank $r=\Theta(d)$, where $d$ is the padding parameter. For every integer budget $r\le j\le r+\lfloor c_*r\rfloor$ and $F=\R,\C$:
\begin{enumerate}
\item $E_{j,F}(T)$ is a strictly positive polynomial-bit rational, exactly computable in polynomial time. One may normalize $E_{r,\R}=1$. The price table is independent of the two attainment predicates and the prescribed field tests at fixed padded output data.
\item The infimum is attained over $F$ precisely when $\phi_F$ is satisfiable. The prescribed necessary old field inclusions and forced entries survive under the stated common rational normalization. No sufficiency or exact field-of-definition assertion is made for the new auxiliary block.
\item At every fixed squared relative factor $A>1$, the minimum literal length of both a rational or Gaussian-rational reconstructed array and a factor list is $2^{\Theta(r^2)}$ when $\psi$ is unsatisfiable, and polynomial when $\psi$ is satisfiable, independently of attainment. An array is required only to have ordinary rank at most $j$ over $F$; its decomposition need not be rational.
\end{enumerate}
The certified starting rank is that of the specified actual subarray, not the full positive-error tensor. All fitting variables are unrestricted ordinary three-factor variables. No extra rank budget, penalty model, or vanishing relative tolerance is used.
\end{theorem}

\subsection{One algebraic offset from an actual ordinary frame}
Use the pinned regular frame at zero tilt of the incidence construction (Capstone Proof Collection, source Theorem 117 and Corollary 120). Its actual length-$\ell$ lists have independent row/sample labels with ordinary paired rank recovery. The retained Schur chart gives a common nonzero scale $\lambda$, a branch scalar $b$, and a terminal scalar $s$. For $p=d^8$, $\xi=2^{-d^{60}}$, $Q=2^{d^2-1}$ and tame $B=2^{\operatorname{poly}(d)}$, actual sufficiently near fits obey
\[
 \lambda=s^{2p}(1+O(B\epsilon)),\qquad |b(b-\xi)|\le B\epsilon |s|^p,
 \quad s=b+((\xi-b)/16)^Q+O(B|s|^6).
\]
Clause rounding on false $\psi$ gives $|b|^3\le B\epsilon|s|^p$ and $|s|\le2\cdot16^{-Q}$. The true branch has ordinary short paths. The false branch has doubly small nonzero Schur scale; the original array reconstruction remains bounded despite its large individual factors. At the attained reference optimum the same real list minimizes over both fields. The regular pinned source has a tame square normalized chart and a reduced positive definite loss Hessian. These are actual geometric and ordinary loss statements; they do not restrict competitors to a chosen arithmetic assignment.

Repeat the frame a fixed number $K$ of times, attach the independent attainment selector and geometric tails with their protected rank allocation. The old reference budget $r_0$ is certified by the separately retained distinguished subarray; with budgets $R_j$ its prices have the form
\[
                       e_D(j,F)=p_{j,F}+R.
\]
Here $p_{j,F}$ is polynomial-bit rational and $R$ is the same exact common attained frame excess across both fields and all budgets, independent of the selector data. The reference can be chosen with an unused positive tail at every desired budget, giving an explicit polynomial-bit lower floor on the price. The old retained unfolding floors and tail scales are also known from the padding. The obstacle to rational prices is the \emph{value} $R$, not a missing rational entry in the printed target.

The normalized chart describes the actual common stationary optimum by a square fixed-degree rational polynomial system $G(x)=0$, involving $O(d^2)$ scalar slots and a tame nonsingular Jacobian. For completeness the scalar count comes from a constant number of $O(d)$-side graph, Schur, regular arithmetic, mask, slack, weighted-copy, successor, endpoint and array-reconstruction slots. In the incidence chart the raw geometrical residual
$\sum_b d'_b\otimes v'_b X'_{ba}-x'_a\otimes v'_a$
is expanded at the exact mark/graph parametrization plus $\lambda$ times its complement; finite product differences divide symbolically by $\lambda$. In arithmetic equations write $\theta=s^p$, $T=\theta V$ and $\lambda=\theta^2a$; divide regular equations by $\theta$ and the terminal by $\theta^2$ through exact product identities. The remaining weights $u=s^6$ have known nonnegative polynomial exponents; the central state copies and row-major successors are unit solves with contraction along the squaring chain. Thus no inverse of the actual doubly small terminal is a printed coefficient. The solved equation $E(U,v)=0$ has tame $E_U^{-1}$. Adjoin $E_U^Tz=\ell_U$, $E_v^Tz=\ell_v$ for the actual ordinary loss $\ell$. Eliminating the solved-coordinate and adjoint variations leaves the reduced Hessian, so the enlarged root system has tame inverse. Its affine terminal is the exact common frame loss times $K$ minus the known rational references.

Take $\eta=2^{-d^L}$, with a fixed large exponent $L$ chosen below, and a rational center $x_c$ within its required polynomial-bit accuracy. The system $G_\eta(y)=G(x_c+\eta y)/\eta$ has uniformly tame derivative and inverse near the root, by finite binomial expansion. Adjoin its terminal adjoint $DG_\eta(y)^T\mu=-e_R$. We can compute the center without printing enormous powers: at ideal $s=0,v=0$ round the successive squarings at polynomial-bit absolute precision and use the normalized inverse estimates; the true hard terminal is far smaller than the requested precision. Solve the bounded adjoint systems at this approximate chart point. The exact output of this regular root system is
\[
                            R=R_c+\eta y_R
\]
with known short rational $R_c$. This is exact, not a truncated series.

\subsection{The auxiliary ordinary value realization}
We require a rational ordinary rank-$m$ helper, $m=O(d)$, whose price is a known rational minus the actual offset. The auxiliary marker stores the $O(d^2)$ bounded root and adjoint coordinates in a small square block of an arbitrary real orthogonal matrix. Pad unused data entries with zero equations; take a power-of-four $n=O(d)$ large enough for a norm-$<1/4$ orthogonal completion. If $r_l$ are fixed rational Hadamard label vectors and $u_l$ the orthogonal columns, use the four-copy frame
\[
                  a_{l,s,t}=\tfrac12(r_l,sr_l,tr_l,st u_l),\quad s,t\in\{\pm1\},
 \qquad m=4n.
\]
It has a rational linear square-marker subspace with exact label supports, sign-block ratios and balanced trace. In a balanced real cube the normalized array is
$C=\sum_i\beta_i^{-1}a_i^{\otimes3}$,
$\beta_i=p_0^Ta_i$, $\beta_i^2=1/m$, $a_i^Ta_j=\delta_{ij}$.
A rational star-tensor target, with strong physical anchor scalings, forces this equality locus over both fields. More specifically, let $J_i$ be the three star tensors with anchor $p_0$ in mode $i$, $P=p_0^{\otimes3}$, and $A_0=(m/2)\sum J_i-(m^2/2)P$. If the three actual anchor contractions are near identity, invertible, transpose-orthogonal normalization of their factor matrices gives the symmetric cube above up to near-identity metric changes. Expanding the bilinear norm and trace, its linear terms cancel exactly against $A_0$; the Hermitian norm retains $2\|\Im C\|^2$. Weight the anchor contractions by the actual mode scalings $D_i=I+(L_i-1)p_0p_0^T$, $t_i=L_i^2-1$. The expression
\[
 \|C-A_0\|^2+\sum_i t_i\|C(p_i)-I\|^2
 +\sum_{i<k}t_it_k\|C(p_i,p_k)-p_0\|^2
 +t_1t_2t_3|C(p_0,p_0,p_0)-1|^2
\]
is exactly a physical ordinary Frobenius loss plus a rational constant, by expanding the three metrics $I+t_i p_0p_0^T$ and using the rational target
$(\otimes D_i^{-1})[A_0+\sum_i t_iJ_i+(\sum_{i<k}t_it_k+t_1t_2t_3)P]$.
Append rational projected matrix units for the linear square marker. Their trace capture deficit is nonnegative. Choosing fixed strong coefficients yields positive residual coefficients for all anchor defects, square-marker leakage and imaginary norm. Equality forces a real balanced basis: the symmetric contractions' distinct joint eigenvectors have controlled transpose-orthogonal conditioning, and conjugation cannot pair different orthogonal column lines because their Hermitian norm is nonzero. For small excess $\zeta$, the trace equation bounds each normalized generator coefficient and eigenvalue separation. A real separated linear combination of slices, the resolvent identity and spectral projectors, followed by real orthogonal polar correction, give distance $O(B\sqrt\zeta)$ to the real frame, including every actual paired-factor coordinate in its canonical gauge. The sign/label conditions give the four-copy lift and its data matrix. The detailed global and quantitative proof is in Capstone Proof Collection, Parts A--B.

The third-anchor strength $L_3=\Gamma$ can be increased independently of the weak error: its actual physical target matrix has diagonal values $\Gamma+(m/2-1)/\Gamma$ off the anchor and
$L_1L_2\Gamma+(3m/2-m^2/2-1)/(L_1L_2\Gamma)$ at the anchor. All nonanchor target slices and the reference residual are bounded independently of $\Gamma$. Hence this helper will consume $m$ actual rank slots even when its scaled price is tiny.

To read root polynomials on unrestricted factors, append rational identity slices in one mode at a time. For paired product matrix $Z$ with Gram $G_Z$, append $\epsilon$ times the coordinate basis of its paired space of dimension $D$. Its best squared loss on span $W$ is $\epsilon^2(D-\dim W)$, and the new factor coordinates at equality are the dual-product columns $\epsilon ZG_Z^{-1}$. Starting from the four-copy frame the actual Grams are $aI+b\mathbf1\mathbf1^T$ with positive rational constants. The explicit inverse of this form shows that identity cycles preserve this type and provide two distinct global mixing ratios. Taking their rational linear combinations separates globally shared and label-tagged data. This makes every fixed-degree polynomial in the stored variables available as physical linear reads, with polynomial dimensions and a fixed number of feature layers; it does not use one rank slot per monomial. Append actual rational projected matrix units onto the common kernel of the polynomial equation reads in pair space. The trace bound makes their exact additive baseline rational, with equality precisely at the regular root. The previous square-root-excess estimate and the normalized inverse of $G_\eta$, followed by a real orthogonal completion correction, give distance $O(B\sqrt\zeta)$ to the full actual root frame. The defining-equation projector has norm one; an inverse of its potentially small row singular values is not needed.

\subsection{Full first variation and exact cancellation}
The physical complementary score must be stationary even under variations normal to the feature equations, not merely along the root-marker locus. Set $h=\eta y_R/(\tau^2 m)$, where $\tau$ is the rational helper scale. Expand bounded-degree equations into virtual quadratic monomials, whose read variables and reverse-chain adjoints are deterministic polynomial functions of the original data and adjoint. Let $q=(1,x)$ contain these primal reads; $Q_h,Q_i,Q_0$ are homogeneous quadratic matrices for $h$, the equations, and the squared anchor respectively. The exact normalized terminal adjoint gives
\[
 (Q_h+\textstyle\sum_i\lambda_i Q_i-h_*Q_0)q_*=0
\]
at the true root. The anchor entry follows by contraction with $q_*$.

For an actual mode $A$ with Gram $a_A I+b_A\mathbf1\mathbf1^T$, let $L,L_l$ denote its global and tagged reads and set
\[
 \mathcal R_A(Q)=a_A\sum_lL_l^TQL_l+b_A L^T Q L .
\]
On reference factors its pair compression is $(G_A)_{ij}q_*^TQq_*$. If $Qq_*=0$ it annihilates the \emph{entire} physical reference vector, including all appended coordinates. Let $U_i,U_h$ denote the quadratic anchor-times-multiplier and value reads on mode $B$. Form the actual rational score on the paired space
\[
 M=\mathcal R_A(Q_h)\otimes I
 +\sum_i\mathcal R_A(Q_i)\otimes\mathcal R_B(U_i)
 +(I-\mathcal R_A(Q_0))\otimes\mathcal R_B(U_h).
\]
At the paired product matrix $Z$ this gives $Z^*MZ=h_*Z^*Z$. For any variation in $A$, the effective matrix is $h_*I$ plus a form annihilating all reference factors by the vector equation; for any variation in $B$, the multiplier and normalization derivatives multiply identically zero pair compressions. Thus $d(Z^*MZ)=h_*d(Z^*Z)$ for \emph{every} physical independent direction. The actual capture $\operatorname{tr}(P_W M)$ is $mh_*$ with zero full first variation, including complex competitors.

Choose rational $c>\|M\|$ and realize $M+cI=K_M$ as the Gram of actual rational target slices (rational LDL and writing each positive rational pivot as binary sums of squares). Their best squared loss on any paired product span is
$\operatorname{tr}K_M-c\dim W-\operatorname{tr}(P_WM)$.
For a sufficiently weak score the universal capture bound first puts any competitive fit into the old root-marker neighborhood. The square-root excess correction and the full stationary differential bound the possible capture improvement by $C\|M\|\zeta$, which can be made at most $\zeta/2$. The nonnegative dimension term is retained. The helper has actual attained price in both fields
\[
                     e_H=e_{\rm base}+\operatorname{tr}K_M-cm-mh_* .
\]
All leading terms are known short rationals. The choice of scales is noncircular: choose the cube/marker scales and weak feature/projector amplitudes from their polynomial dimension and numerical conorm bounds, then $\tau$ from the known old positive-price/retained-floor bounds; enlarge the independent strong pivot $\Gamma$ afterward. Finally choose the fixed recenter exponent $L$ above the known polynomial degrees of all numerical bounds. The unit-value physical score norm has tame bound $B_M$, and the actual coefficient is $\eta/(\tau^2m)$ times that score, so its target norm and Taylor coefficient are small enough. Root storage rank is independent of recenter bit length and of repeated packet count. Every printed coefficient, including the rational projectors and LDL slices, requires polynomial bits; no exact algebraic coefficient is printed.

\subsection{Ordinary allocation and the price table}
There are two rectangular pivot blocks, the old independent-attainment selector and the new helper. Their internal bases are not isolated rank-one charts. Let $W$ denote an arbitrary competitive paired product plane on the joint target $D\oplus\tau H$. Its retained unfolding floors give full dimension $J=R_j+m$ and a conditioned graph over the old isolated chart and rectangular pivot planes. Write $\sigma$ for the mixed leakage divided by the retained floor. Near each rectangle $e_k\otimes V_k$ use coordinates $(x,v)$ over $S_{\rm other}\oplus V_k$, with all other rectangles allowed in $S_{\rm other}$. The mixed maps $A,B,C_i,D_i$ have norm $O(\sigma)$. For any localized actual product, after fixing the middle pivot, the two exact product identities are
\[
 x=P_S[(u_i(Av+Bx))_i],\qquad C_i v+D_i x=u_i v.
\]
The operator map $X\mapsto P_S[((A+BX)(C_i+D_iX))_i]$ is a contraction on the small linear maps $V_k\to S_{\rm other}$. Its fixed point makes $x=Xv$ for every such actual product, by subtracting and absorbing the small residual. Hence at most $\dim V_k$ independent lines belong to each rectangle, regardless of the other counts. The old isolated chart bounds and the full dimension force exactly those counts simultaneously.

A bounded last-mode graph shear kills the helper products on the old axes and preserves the old target. The old pure error changes by at most $C\sigma b$, where $b$ is mixed error. Orthogonal projection of helper columns onto its counted near-rectangle product subspace gives the reverse comparison: their foreign-foreign component is controlled by the last-graph map on the mixed component, and the perpendicular complementary span has foreign conorm close to one. Thus the helper pure error changes at most $C\sigma b'$. Summing squared comparisons costs at most $C(v/m_0)(b^2+b'^2)$, where $v$ is the competitive residual and $m_0$ the retained floor, at most half the mixed loss in the onset. The exact equality and excess comparisons hold for every ordinary competitor, not from an assumption of general rank additivity. In particular the rank-$R_j$ extracted old loss has excess no greater than total excess above the sum of infima.

It follows that
\[
 \begin{split}
 E_{J,F}(D\oplus\tau H)
 &=p_{j,F}+R+\tau^2[e_{\rm base}+\operatorname{tr}K_M-cm-mh_*]\\
 &=p_{j,F}+R_c+\tau^2[e_{\rm base}+\operatorname{tr}K_M-cm].
 \end{split}
\]
This is the exact rational table, not a numerical cancellation. It is positive and the helper attains over both fields, so equality has precisely the old attainment decisions, with the old necessary field inclusions and designated entries. The helper data are independent of those selector decisions. Take $r=r_0+m$ by keeping the original genuine distinguished subarray and the actual strong rank-$m$ helper slice on fresh coordinates. Their corresponding unfolding ranks add, certifying the lower bound; concatenate their earlier border path and ordinary matrix decomposition to get the upper bound. This certifies this subarray, not the full positive-error target. The old geometric tail count can cover the desired fixed surplus without changing the rank parameter. Normalizing the positive real initial price uses a rational squared-norm embedding with rational left inverse, not an irrational rescaling.

\subsection{Hard output in original coordinates and distributed precision}
The extraction may involve algebraic shears, so it is not an arithmetic algorithm on the printed array. Instead, on retained first/last coordinates the actual fit has square full-rank matrices $F,L$. The hard Schur directions give $L=L_0+L_s$, $\rk L_0\le J-b_0$, $\|L_s\|\le B\lambda_*$ with $\lambda_*\le2^{-2^{a d^2}}$ and $b_0\ge K c_0d$. Reverse the bounded shears retaining the added marker slots. Exclude the new helper's $m$ arbitrary product lines, old selector's $t_0$ arbitrary lines and $u=O(K)$ central-direction losses from the first-factor bank. Its tame left inverse yields $F=F_b+F_e$, $\|F_b\|\le B$, $\rk F_e\le m+t_0+u$; $F_b$ is obtained from an actual bounded unfolding submatrix. Choose fixed $K$ after $m,t_0$ so $b_0-m-t_0-u=\Omega(d)$. Only one packet's normalized root is encoded, with its known multiplicity, so this is not circular.

An integer middle covector $(1,z,\ldots,z^{n_2-1})$ can avoid all nonzero middle factor polynomial roots among polynomially many integers. Its actual contraction $F D_zL$ is invertible and tame from the retained unfolding ranks. Decompose into $F_eD_zL+F_bD_zL_0+F_bD_zL_s$. The first two terms have combined rank at most $J-b_0+m+t_0+u$, the last norm at most $B\lambda_*$. Consequently its actual nonzero determinant obeys
$|\det(FD_zL)|\le B^J\lambda_*^{b_0-m-t_0-u}$.
If $D_*$ is the product of denominators of the original printed real/imaginary array components, $D_*^J\det(FD_zL)$ is a nonzero Gaussian integer. Hence the original bits are at least
\[
 \log_2 D_*\ge\frac{b_0-m-t_0-u}{J}\log_2(1/\lambda_*)-\log_2 B
 =2^{\Omega(r^2)} .
\]
This proof is on the array prior to any algebraic shear, and is valid after undoing any known rational embeddings with their short rational left inverses. Expanding a short factor list would give a short array. Conversely concatenate the original hard upper path (or cheap short path) with a polynomial-bit rounded attained helper list. The helper's excess can be made below the known unused-tail price floor times any desired fixed relative slack, so there are matching upper and cheap bounds. This proves Theorem~\ref{thm:rational-capstone}; the detailed complete ordinary score, rank and source proof is in Capstone Proof Collection, Parts A--B.

\begin{corollary}[Distributed precision and large cancellation]\label{cor:rational-density}
The construction in Theorem~\ref{thm:rational-capstone} admits rational real isometric encodings preserving its exact price table, distinguished rank and independent attainment. With randomized polynomial-time selection (or common polynomial advice), at squared loss at most $2^{d^{11}}E_{j,F}$ on the hard branch every actual array and every actual factor list has a fixed positive fraction of coordinates requiring shared free-exponent significands of length at least $2^{a r^2}$ for some $a>0$. These estimates persist on arbitrary half-retention of the full mode axes. At least a fixed positive fraction of actual simple terms have norm at least $2^{2^{a r^2}}\|Y\|_F$. Moreover on a separately padded variant with $c_*=1/100$ the same positive density holds when real and imaginary components have independent free exponents (for array positions, already the real component suffices). The randomized failure probability is $\exp(-\Omega(d^3))$. There are uniform deterministic real-isometric variants with these full shared-exponent array and first-factor density bounds across the original fixed surplus. On the separately padded $c_*=1/100$ pinned source, a deterministic variant forces full separate-exponent first-factor density at arbitrary near fits. The deterministic separate-exponent array endpoint is Theorem~\ref{thm:full-deterministic-split}.
\end{corollary}

\begin{proof}[Proof and quantitative mechanism]
Use linear-size retained-coordinate unions, including the original and new strong pivots, and rational isometric encodings of selected Gaussian test matrices by the Cayley block $2V(I+V^TV)^{-1}$ together with its orthogonal complement. Take real rational replicas so designated tests dominate the entire expanded physical dimensions; half of the full modes then contains a fixed fraction of quarter-retained individual banks. The actual test lifts are obtained from the partially decoded unfolding times the right inverse of its retained rows. This is an exact lift of the actual mode space even for a competitor outside the isometry range. The Gaussian sparse-space exclusion holds simultaneously for quarter-retained banks and spans of a fixed linear number of $s$-sparse vectors, $s$ a small constant multiple of $d$. Its proof takes nets of sparse-space projectors and $t$-planes, with Gaussian small-ball exponent dominating both entropies. Each hard middle slice is full rank on a linear number of columns but doubly close to a lower-rank matrix; the actual image is within a tiny directed gap of the test range. Shared free exponents can be restored on cheap nonzero evaluated entries because actual magnitudes and reciprocals are tame. For factors use ratios to cheap nonzero coordinates to remove arbitrary printed gauges. A fixed-degree sparse completion height test then forces a linear number of marked positions per linear number of rows: if not, the cheap partial matrix admits an exact small nullspace by the positive-minimum lower bound for a coercive quartic with only $O(d(s+t))$ variables. Its image would contradict the Gaussian exclusion. Full retained unfolding conorm and $L_s$ on $\ker L_0$ imply a linear number of term norms at the doubly exponential scale by the singular-value min--max bound. Sum the retained bank counts to obtain full-coordinate fractions.

For separate exponents the pinned terminal has near-positive real phase: factoring the false-branch bit equation gives $|b|\le 2B\epsilon |s|^p/\xi$, whence $s/((\xi/16)^Q)=1+o(1/p)$ and each packet's $\lambda/((\xi/16)^Q)^{2p}=1+o(1)$. Padding the noncentral singleton rows and repeating the old frames at the stated smaller surplus makes the hard row count exceed $.95J$. The real part of a retained slice has a doubly close neighbor of real rank $k_0=2(J-b_0+m+t_0+u)$. The actual good real input space is obtained by retaining hard first axes, killing $F_e^T$, requiring support of $F_b^T$ on hard row labels before contracting the middle factors, and killing the low last matrix. Its codimension $c_b$ is at most $6(J-b_0)+2(m+t_0+u)$; the rank margin $l-k_0-c_b$ is linear for $l=J$. The actual slice maps this good space injectively into a space with tiny directed gap to the real Gaussian range. Real component magnitude floors restore only the needed real exponents. The analogous factor slice uses an allowed $1,\pm i$ phase switch and cheap real pivot ratios.

Here is the fixed-degree completion improvement which avoids logarithmic loss even though the whole real slice is not assumed injective. For every set of $k_0+t$ actual columns with at most $s$ marks per column, minimize
\[
 \|(M_I+S)X\|^2+\|X^TX-I_t\|^2+
                  (\|S\|^2+v^2-C^2)^2 .
\]
Only marked entries of $S$ are unknown, $C$ tame. Its positive minimum, if any, has negative logarithm at most $2^{O((k_0+t)(s+t))}2^{a'd^2}\operatorname{poly}(d)$ by degree-four elimination, incompatible with the actual doubly small low-rank distance. Choose $t,s$ sufficiently small fixed multiples of $d$ and $a'$ small. Thus each such column subset has a $t$-plane exact kernel after its own sparse correction. Select these kernel planes adaptively: at each stage take an information coordinate set for the previously generated kernel span, and choose the next column subset outside that set. The new plane intersects the old span trivially. The linear rank margin permits a fixed number of stages until the generated span has dimension at least $c_b+t_*$ for fixed small linear $t_*$. Its image is contained in the span of the union of the sparse correction columns (only a fixed linear number, even though different corrections are allowed on the same original column). Intersect with the good real space. Its image contains a $t_*$-plane which projects injectively with tiny gap to the Gaussian range, contradicting the enlarged sparse exclusion. No joint large-degree determinant or large simultaneous unknown system is necessary. Apply the same argument to the phase-switched last-factor ratios and sum the disjoint retained banks. This supplies the separate-exponent full fraction. The exact source, all-scale estimates, and complete independent-component argument are given in Capstone Proof Collection, Part C. The rank and price conclusions are unaffected by these rational isometries.
 
For the deterministic strengthening, use rational moment-curve test banks with a polynomial-size node grid. Their all-row conorm, old-line and triple-target evaluation floors follow by numerical Vandermonde inversion and sequential finite grid avoidance. The new deterministic array argument uses the bivariate grid lemma in the supplied precision proof (Capstone Proof Collection, Part D), not the Gaussian sparse-plane exclusion. For row and column polynomial evaluation codes $C_x,C_y$ of respective dimension $k_x,k_y$ on $m_x,m_y$ distinct nodes, assume $k_x/m_x+k_y/m_y\le1-\nu$ for a fixed $\nu>0$. A sufficiently row-and-column sparse matrix in the sum of the row-code and column-code spaces is zero. Indeed a nonzero low-bidegree polynomial $W$ vanishing on the sparse support makes the two code parts agree up to sign after multiplication. Interpolate the resulting polynomial $H$ of enlarged bidegrees $L_x,L_y$ with $L_x/m_x+L_y/m_y<1$. If a mixed irreducible factor of $W$ of bidegree $(u,v)$ does not divide $H$, the Sylvester determinant resultant has degree at most $uL_y+vL_x$ but vanishes with multiplicity at least $v$ on each $x$ node. The transposed argument supplies at least $u$ on every $y$ node. Thus $\max(m_xv,m_yu)\le uL_y+vL_x<\max(m_xv,m_yu)$, a contradiction. Cancel all mixed factors, then the pure factors divide by interpolation. The remaining row/column discrepancy has too many nonzero evaluations for its sparsity. This gives injectivity of the mixed parity-check map $E\mapsto H_yEH_x^T$ on sparse supports. Rational denominators and a full-rank minor give a uniform reciprocal-tame support conorm; tiny perturbations of the checks preserve it.
 
The actual lifted row and column spans of every encoded nearfit are close to the evaluation ranges. Project the parity checks onto their orthogonal complements to obtain exact checks on the actual spaces, with tiny perturbations. In each retained array slice remove the few rows/columns exceeding the allowed mark count. Choose $m_x=k_x+\lfloor\vartheta d\rfloor$ surviving nodes on the first side and a sufficiently large fixed linear last bank, retaining the strict sum-rate margin. If too few marks occur, a completion $M'$ changing only marks and satisfying an approximate row parity check in the tiny allowed ball, together with the actual column parity check, must equal the true $M$ by mixed-check support injection. Add to the previous quartic the squared new row-check violation and its norm-ball slack. An exact zero is impossible by the rank of the selected independent columns; the actual near-rank neighbor yields a doubly small objective with exact checks. The real variable count is $O(\delta^2 d^2+lt+\vartheta d^2)$ using few marks and the short parity-check complement (twice for complex components). Choosing the constants sufficiently small contradicts the fixed-degree height estimate. Hence every retained slice has a positive fraction of expensive shared significands, uniformly without random selection. This proof is valid on the actual old nearfit interface with rank margin $b_0-2(m+t_0)-u$.
 
For deterministic first-factor density isolate one actual hard packet by paired middle/last eliminations keeping all first axes. Its actual first vectors are unchanged except for tame compensating gauges, and its extra first rows have zero target. The tame single-packet bank gives $F_h=F_b^h+F_e^h$, $\|F_b^h\|$ tame, $\operatorname{rank} F_e^h\le u_h$, where $u_h$ is the constant central direction defect of one packet, not the global linear defect due to both arbitrary marker bases. There are linearly many hard first columns of magnitude at least $1/(B\lambda_*)$. A sufficiently large fixed linear first bank has many common cheap, nonzero well-scaled rows for any fixed number of such columns if the expensive density were small. Normalize by cheap coordinate ratios, which remove arbitrary independent gauges. Selecting $u_h+1$ columns gives an actual independent cheap matrix doubly close to rank $u_h$, contradicting the denominator lower bound on a nonzero constant-size minor.
 
For split components on the pinned smaller-surplus source we may make this argument real. The full selected first direction of each hard row satisfies $\lambda_0 f_b=d_g^{\rm ext}+o(1)$ in canonical paired gauges with error below the deterministic evaluation floors, where $d_g^{\rm ext}$ is its known real old direction, extended by zero. In the non-$U$ first rows, measured paired-label plus $U$-slice completion coefficients have tiny $U$ component because these rows belong to the pure label bank at base; the extra first rows have zero target. This establishes the phase on all first axes, not just the central read. The single-packet bounded matrix's real base label rows form the orthogonal projector $P_0$ of rank $l_h-u_h$; at most $u_h$ of these rows are omitted in retained coordinates. Choose $m_0=6u_h+1$ huge cheap columns after deletion of their mark unions, switch each by $1$ or $\pm i$ so its real gauge component dominates, and normalize by an inexpensive real pivot. The surviving actual normalized real matrix is of the form $M_b+M_e$, where $\|M_b\|\le B\lambda_0$ and $\operatorname{rank}_\R M_e\le2u_h$. The projected base $P_0$ has at least $m_0-2u_h$ singular directions on the selected columns and retained label axes, since requiring its image and zero omitted rows costs at most $2u_h$ dimensions. The near-real actual first lift and diagonal real gauge changes preserve these directions in $M_b$ at conorm at least $\lambda_0/B$. Hence $\operatorname{rank}_\R M\ge m_0-4u_h>2u_h$; its nonzero $(2u_h+1)$-minor is doubly small, whereas all entries are short ordinary real ratios. This contradiction yields deterministic full separate-component density in first-factor positions. Sum over disjoint retained banks, with comparable full mode dimensions. The donor grid and deterministic shared arguments originate in the additional deterministic precision proof reproduced in Part D; the packet extraction and split-component extension transfer them to the joint rational-price construction. The complete donor and transfer proofs are preserved in Part D. No deterministic split-component array density is claimed by this corollary; see Theorem~\ref{thm:full-deterministic-split}.
\end{proof}

\begin{corollary}[Intrinsic arithmetic and numerical output complexity]\label{cor:intrinsic}
For the hard branch of Theorem~\ref{thm:rational-capstone} at every allowed budget and every fixed relative squared loss factor, consider an affine representation of the entire array or factor-coordinate list (real and imaginary components collected together)
\[
                     Z=Z_0+\sum_{i=1}^{k}\alpha_i Z_i ,
\]
where the templates have rational coefficients of individual bit length at most $H=\lfloor2^{a r^2}\rfloor$, and the shared multipliers $\alpha_i$ are arbitrary real numbers. Templates may depend on the actual fit; no bit bound on the multipliers is required. Then every such factor-list representation has $k=\Omega(r^2)$, and every array representation has $k=\Omega(r^2/\log(r+2))$. These are lower bounds, not claims about compressed general circuits or a sharp $O(r^2)$ factor upper bound in the enlarged physical dimensions.
 
For every actual product list for such a fit, the real relative coefficient-error map $z\mapsto\sum_i z_i A_i$ on its simple terms has $\Omega(r)$ singular directions of singular value at least $2^H\|Y\|_F$. In the indicated deterministic real-isometric test encoding, independently perturbing all factor coordinates by multiplicative fair signs of any fixed relative amplitude in $(0,1/2]$ puts the resulting fixed list within $\|Y\|_F$ of any prescribed array with probability at most $2^{-\Omega(r^2)}$; adaptive refitting in a different noise model is treated in Corollary~\ref{cor:adaptive-repair}.
 
Lastly the randomized or common-advice distributed encoding forces common-field arithmetic height: for any common real number field $K$ of degree $D$, a fixed positive fraction of actual array and list positions contains a component outside $K$ or of logarithmic absolute height $h$ with $D(1+h)\ge H$. The pinned smaller-surplus variant has the same conclusion already for real array components and for at least one component per marked factor coordinate, uniformly even on complex nearfits. These density claims inherit the arbitrary half-retention guarantee. All these transfers preserve the rational prices and independent attainment of their stated source variants.
\end{corollary}
\begin{proof}[Proof mechanism]
After decoding, the coefficient map has Gram $(P'^*P')\circ C$, with $P'$ absorbing each tame last norm and $C$ the Gram of unit last directions. The retained unfolding on $\ker L_0$ gives $P'^*P'\succeq M_*^2Q$, $M_*\ge1/(B\lambda_*)$, $Q$ a rank-$b_0$ projector. Schur positivity yields $0\preceq Q\circ C\preceq I$ and trace $b_0$, also for its real part on real coefficients. At least $b_0/2$ eigenvalues exceed $b_0/(2j)$; rational decoding costs only tame factors. For the noise bound omit arbitrary marker/helper terms, leaving linearly many enormous old terms with normalized middle/last evaluation floors. Condition on other terms and perturbed first factors and choose a real covector with inverse-polynomial evaluations on the selected first directions. A large middle-matrix singular value gives a max-volume column minor and restricts linearly many independent last-coordinate noises per retained row to tiny intervals; in the low-singular-value case the remaining middle columns lie near a max-volume smaller span and conditioning its determining coordinates similarly restricts independent middle noises. Each interval contains at most one fair sign. Union over selected subsets costs $2^{O(r)}$ versus $\Omega(r^2)$ constrained positions. The exact conditional minor bounds for arbitrary real or complex lists and prescribed arrays are in Part E.
 
Homogenize the affine template dictionary using a positive anchor $x_0$ on the unit sphere of $k+1$ real variables. The factor dictionary has cubic reconstructed output; impose a strict squared-loss threshold within the hard onset. Short coefficients bound homogeneous term norms by $2^{3H+\operatorname{polylog}(d)}$, so the actual doubly enormous term forces $x_0\le2^{-2^{c d^2}}$. The strict-cell height lemma of Part E bounds the log reciprocal positive maximum of the product of strict polynomials by $D_0^{O(k+1)}(B_0+1)$, with degree bound $D_0$ and cleared coefficient bits $B_0$. It follows from minimizing the squared equation residual minus a small multiple of the strict product plus a smaller coercive regularizer: the minimizer is in the strict interior and critical monomial reduction supplies the limiting positive-value eliminant. Here $D_0$ is fixed, $B_0=\operatorname{poly}(d)(H+1)$, and the product contains $x_0$, giving $k=\Omega(d^2)$.
 
For arrays undo rational embeddings in the affine templates, fix the actual retained unfolding pivots and nonsingular integer middle contraction $A$. Ordinary rank $j$ on that chart is equivalent to simultaneous diagonalizability of the slices $B_sA^{-1}$. Encode commuting matrices, a fixed basis of the generated algebra in words of length $\le j^2$, its nonzero pivot, closure and nondegenerate trace pairing (positive definite over $\R$). In a triangularization zero diagonal elements pair to zero against all; nondegeneracy forces an injective diagonal algebra. Over $\R$ positive trace pairing excludes any nonreal eigenpair by real polynomial interpolation. Clearing denominators gives polynomial degrees, with no extra list variables in the dictionary. All true points obey the hard-onset determinant bound on that contraction. The same strict-cell lemma, now with $D_0=\operatorname{poly}(d)$, gives $k=\Omega(d^2/\log(d+2))$.
 
For common-field height, placewise projective-height estimates in the critical-elimination determinant of a sparse-completion quartic replace rational clearing: $n$ unknowns give height at most $2^{O(n)}\operatorname{poly}(d)(1+A)$ for cheap components of heights $\le A$ in $K$. Product formula at the selected embedding adds the degree multiplier $D$ to the log reciprocal root bound. With $D(1+A)<H$, the doubly small gap contradicts positive minimum. Real cheap-pivot ratios increase height only additively. Apply Gaussian exclusion in the shared case and adaptive small-kernel completion on the pinned good real spaces for the independent-component case. The identical replica counts yield the stated retention robustness. Part E contains the intrinsic precision proof, its expanded-helper transfer, and targeted independent checks. The deterministic arbitrary-nearfit common-field height question remains separate; Corollary~\ref{cor:adaptive-repair} treats adaptive last-factor refitting.
\end{proof}

\begin{corollary}[Erasure-robust intrinsic representation complexity]\label{cor:erasure-dictionary}
For the pinned smaller-surplus variant ($c_*=1/100$) of Theorem~\ref{thm:rational-capstone}, there is a deterministic polynomial-bit rational isometric test extension preserving its certified distinguished border rank, exact rational prices, independent attainment and sharp literal output bounds. Fix a squared relative loss factor $A>1$. There are constants $a,\rho,\kappa,c_1>0$ such that, on the hard branch, every ordinary rank-at-most-$j$ fit of squared loss at most $AE_{j,F}$ obeys the following restrictions, for every allowed budget and $F=\R,\C$. Write $d=\Theta(r)$ and $H_0=\lfloor 2^{ad^2}\rfloor$.

\begin{enumerate}
\item After arbitrary deletion of at most a fixed fraction $\rho$ of the literal array positions, every affine representation of the remaining real and imaginary components using common real parameters and individual rational coefficients of bit length at most $H_0$ requires at least $\kappa d^2/\log(d+2)$ shared parameters. The deletion set, parameters and affine forms may depend on the fit, and the parameters need not be algebraic.
\item More generally, suppose the retained components are rational functions of $k$ common real parameters, each of numerator and denominator degree at most $B\ge1$, with rational coefficient bit lengths at most $H_0$ and nonzero denominators at the parameters. Then
\[
                 (k+1)\log_2((d+2)(B+1))\ge c_1d^2 .
\]
Consequently separate binary exponents cannot evade the significand bound merely by choosing a small dictionary of very widely separated ranges, or by expressing them as bounded-coefficient integer combinations of a small common list of unrestricted integer scales. In the latter case the degree bound is replaced by $\max(1,kB)$ when each exponent coefficient is bounded by $B$.
\item There is a uniform positive fraction of array positions with at least one component of significand length $2^{\Omega(r^2)}$ at every attained exact hard optimum, allowing independent free binary exponents in the two components. The same deterministic density holds at fixed relative loss for fits satisfying the relative imaginary-plane approximation condition in Part F of the Capstone Proof Collection: on the joined test stacks, for one fixed direction, each imaginary plane is within relative Frobenius error $2^{-d^8}$ of the real bivariate polynomial evaluation space of degree at most $3D$ in each variable, with $D=\Theta(d)$ the native size bound. In particular this includes fits in the exact encoding ranges in any two modes and fits with both outer mode spaces invariant under complex conjugation.
\end{enumerate}
The encodings use rational replicas of the test stacks, so the erasure and density conclusions concern the full physical array. They do not assert arbitrary half-subcube retention for the matched shifts. This is a resistance to arbitrary erasures in the shared-parameter representation model, not a lower bound for arbitrary symbolic circuits. This corollary alone does not imply unrestricted deterministic separate-exponent density for arbitrary off-range nearfits; Theorem~\ref{thm:full-deterministic-split} supplies a separate proof on a larger grid.
\end{corollary}

\begin{proof}[Proof mechanism]
Additional real rational Vandermonde and polynomial test stacks are chosen by paired evaluation injectivity. Greedy interpolation constructs a witness minor on every retained paired base space and every matched grid shift; finite integer interpolation combines the witnessing polynomials while maintaining reciprocal-tame conorms. The first and last native coordinate selections use rational approximate maximum-volume minors: swapping any row whose interpolation coefficient has modulus above two increases the absolute determinant by a factor above two, and polynomial input heights bound the number of swaps. Thus the lifts to the full original hard frames, including dependent labels, have polynomial norm. Retain the strong marker and helper pivots and the selected tails, omitting only a part of norm $O(\sqrt{E_{j,F}})$. After the two outer and middle test inverses, the decoded witness has rank at most $j$ and squared loss below $2^{d^{10}}E_{j,F}$, inside the original $2^{d^{11}}$ hard onset. This threshold is a short rational from the actual price table.

Balance the polynomial physical dimensions by rational replicas of entire test stacks, with known weights. Averaging over test triples reduces arbitrary deletion of a sufficiently small fraction of the full array to at most $\rho' d^3$ erasures in one linear-size test cube. The matched shifts sample disjoint sets of positions; one shift on each side has few erasures. Trim high-mark rows and columns. The two actual unfolding ranges admit systematic check matrices within tiny directed gap of the appropriate polynomial codes. With the observations fixed, differentiation of the recovery equations $HA=0$ gives $H\dot A+\dot H A=0$. Multiplication by the other actual check $K^T$ yields $H\dot A K^T=0$. Sparse-support mixed-check injectivity forces $\dot A=0$, then the pivot minor forces $\dot H=0$. Select square independent subsystems, with $m$ graph and missing-entry variables whose coefficient in the $O(d^2)$ count can be made arbitrarily small. Exact recovery of the surviving fibers uses two Cramer solves, not an assumption that all nearfits lie in the exact encoding ranges.

For the polynomial feasibility test after reconstruction, repeated middle projective lines are allowed. Choose a nonsingular contraction $A_0$ and a pencil $M$ with distinct eigenvalues on the $g$ distinct projective line groups. Fix a nonzero vectorized pivot of $I,M,\ldots,M^{g-1}$. Enforce the monic relation for $M^g$ computed by Cramer's rule, its nonzero discriminant, and membership of every restricted slice $B_iA_0^{-1}$ in the span of those powers. These equations imply simultaneous diagonalizability even with repeated eigenspaces. Every strictly feasible decoded array therefore has ordinary rank at most $j$ and the stipulated short rational loss threshold; the original hard retained conorm forces its outer ranks to be $j$ and the original Schur estimate bounds the nonzero contraction determinant by a doubly small quantity. This applies to every feasible chart solution, not just the original witness.

The regular square quadratic system in the $m$ recovery variables has nonsingular graph Jacobian. On its regular graph minimize the squared residual of the remaining equations minus a small multiple of the product of strict feasibility factors, with a smaller generic tilt in the homogeneous shared-parameter coordinates. The minimum lies in the strict interior and such generic critical roots are nonsingular. Perturb the graph equations by pure cubes and the free-coordinate critical equations by sufficiently high pure powers. Reduction of monomials strictly lowers degree (weighted degree for rational-function dictionaries). The observation characteristic determinant has order $3^mD_0^{O(k+1)}$ with $D_0=\operatorname{poly}(d)(B+1)$; its successive specialization gives a reciprocal-root bound on the positive maximum of the strict product. The coefficient length is at most $\operatorname{poly}(d)(B+1)^{O(k+1)}(1+H_0)$. Choosing the recovery constants first and $a,c_1,\kappa$ sufficiently small contradicts the doubly small determinant bound if the dictionary is too small. Affine templates take $B=1$.

Finally, on a relatively polynomial imaginary plane, a nonzero plane has only $O(d)$ times the sum of its side lengths entries below $2^{-d^7}$ of its norm: otherwise two successive polynomial interpolations force the approximant itself to have negligible norm. A fixed sufficiently large number of replica stacks makes the average of these exceptional positions small on one test cube. If expensive entries were also sparse, use one dyadic scale per surviving nonzero plane to express all retained imaginary components by short rational coefficients, leaving only $O(d)$ free scales; real components have the target evaluation floor. This contradicts the erasure bound. Exact optimizers lie in the product of the rational isometry ranges by strict orthogonal projection, and the conjugation-invariant case uses relative projection onto the polynomial ranges. Absolute nearfit error alone does not give that relative condition. The complete source construction, quantitative decoder, corrected rank certificate, eliminant proof, and independent checks are given in the Capstone Proof Collection, Part F.
\end{proof}

\begin{theorem}[Deterministic independent-exponent precision throughout fixed surplus]\label{thm:full-deterministic-split}
Fix any real constant $c>0$. The pinned rational-price source of Theorem~\ref{thm:rational-capstone} admits a uniform deterministic polynomial-time real rational isometric test encoding, with polynomial physical dimensions and polynomial input bit length. Retain the certified common true border rank $r=\Theta(d)$ (over $\R$ and $\C$) of its distinguished subarray and allow all integral budgets $r\le J\le r+\lfloor cr\rfloor$ on the same input. For sufficiently large padding $d$, throughout this interval and over each field $F=\R,\C$, every hard-branch actual fit $Y$ satisfying
\[
             \rk_F(Y)\le J,\qquad
             \|Y-T\|_F^2\le 2^{d^{11}} E_{J,F}
\]
has a fixed positive fraction of its literal array positions at which at least one real or imaginary component requires $2^{a r^2}$ significand bits, for some $a=a(c)>0$. Each component independently may use a free integer binary exponent, with only its reduced rational significand charged; an unrepresentable component has infinite cost. The positive fraction and $a$ depend on $c$, not on the formulas, budget or fit. The conclusion persists after retaining arbitrary halves of the three coordinate sets.

The same construction preserves the positive polynomial-bit rational exact price table, independent real and complex attainment, and sharp fixed-relative literal array and list bounds, including polynomial-cost cheap outputs. The deterministic split first-factor density, large-term mass and relative coefficient-map singular-direction bounds, and fixed-list multiplicative fair-sign instability carry over in their stated scopes. Corollary~\ref{cor:adaptive-repair} covers adaptive last-factor refits. The separately proved randomized real-component-only and common-field height claims are not identified with this deterministic array theorem. No restriction on the imaginary magnitudes, directions, support or exponents of the actual nearfit is made, and the expensive component may differ from entry to entry. The statement is not uniform as $c\to\infty$ and does not lower-bound the cost of an arbitrarily rounded array that violates the rank constraint.
\end{theorem}

\begin{proof}[Proof mechanism]
Choose an integer $L>c$ and repeat the zero-tilt hard packet a fixed number $K$ of times, keeping one selector and one rational-price helper with known root multiplicity. The helper and selector slot counts $m,t_0=O(d)$ are independent of $K$ and the exceptional count is $u=O(K)$. Choose $K$ so the hard row count $b$ satisfies $b-2(m+t_0)-u\ge\beta d$ with fixed $\beta>0$. Add $Lr+1$ principal tails outside the distinguished core. The least retained tail has polynomial logarithmic inverse height $O_L(d^{41})$; the seed and weak coefficients are negligible against this floor. At budget $J=r+k$ the rank bound $J-b+m+t_0+u$ after removing the doubly small Schur term grows with $k$ by the same amount as $J$. The deficit therefore remains linear in $d$ without requiring that the hard rows comprise almost all of $J$. The calibrated price cancellation and unused positive tail apply at every budget on this input.

Use polynomial-sized deterministic test grids of $N=d^4$ nodes per mode. The two outer tests are Vandermonde rows and the middle polynomial vector has degree at most $3D$, where $D=O_L(d)$ bounds the native retained dimensions. A balanced finite interpolation construction ensures injectivity of the paired tests for every budget and shift with adequate overlap and preserves the real entry and direction floors. Cayley isometries and rational replicas preserve prices and all rank budgets. Any large box of these grids contains a pair of sampled anchors of linear sizes, whose marked entries have quadratic count with arbitrarily small leading coefficient. The corresponding recovery sample has only $O(d)$ coordinate planes in each direction.

The argument of Corollary~\ref{cor:erasure-dictionary}, applied to those samples, yields the following local restriction: on a box of sides at least $\alpha N$ for any fixed $\alpha>0$, after deletion of at most $\mu_\alpha N^3$ entries, the remaining components cannot all be written using short rational affine forms in one arbitrary scale per incident coordinate plane and one global scale. Here $\mu_\alpha>0$ and the short-length exponent depend only on $\alpha,L$. The recovery Jacobians are square independent subsystems of the two anchor equations. Sampled outer and middle modes are decoded by bounded-stage rational inverses, with the dependent native rows restored on the reference pivots. The total inverse loss of order $2^{O_L(d^{20})}$ is absorbed by the available residual-to-conorm exponent $d^{35}$; the decoded point is in the unweighted hard chart. A fixed integer contraction $A_0$ and a distinguishing pencil $C_*$ reduce the rank test to polynomial equations: for $s$ distinct projective middle labels, the trace matrix $(\operatorname{tr} C_*^{a+b})_{a,b<s}$ is nonsingular by a Vandermonde factorization with positive multiplicities. Recover the monic annihilating polynomial and the degree-below-$s$ slice expressions by this matrix, enforce the full matrix equations and nonzero discriminant, and obtain ordinary rank at most $J$. This allows repeated marker and helper labels. Every strictly feasible decoded point satisfies the original doubly small hard determinant bound, not merely the actual witness. Only $O(d)$ free scale parameters and arbitrarily few quadratic recovery variables enter the mixed-variable height argument of Part F.

The new finite-grid ingredient is an agreement principle for polynomial lines. If vertical and horizontal polynomials of degree at most $b$ agree at a positive fraction of crossings on grids of size comparable to $N$, with $b^3=o(N)$, then a bivariate polynomial of separate degrees at most $b$ agrees identically with a positive fraction of the vertical lines. To see this, choose a nonzero polynomial $Q(x,y,t)$ of separate degrees $D',D',k$, where $k=\lceil\sqrt{N/b}\rceil$ and $D'=\lceil10\sqrt{Nb}\rceil$, vanishing identically on both families of graphs; the number of coefficients exceeds the number of imposed linear equations. Put $L'=D'+kb$. Outside $O(NL')$ exceptional crossings, multiplicity equals the first nonvanishing derivative order on each graph. At an agreeing crossing, the two independent graph tangents annihilate the initial homogeneous form, so it is a power of a linear form with nonzero $t$ coefficient. A fixed derivative of $Q$ then gives a simple implicit equation on that vertical line and its agreeing neighbors. Expanding in $x-x_i$ to order $b$, the $s$th implicit coefficient has denominator $q^{2s-1}$ and numerator degree at most $(2s-1)L'$ in the remaining coordinate, where $q$ is the nonzero first derivative. At the good horizontal neighbors this expansion is exactly their degree-bounded polynomial. Distinct recovered rational polynomials have at most $4bL'=o(N)$ common neighbors. Inclusion-exclusion clusters a positive fraction of vertical lines into a single expression, which is a bivariate polynomial by interpolation on $b+1$ lines.

Apply this principle twice to a sum of coordinate-plane polynomials
\[
           F(x,y,z)=A_x(y,z)+B_y(x,z)+E_z(x,y)
\]
of separate degrees at most $b$. If every plane has a fixed positive fraction of zeros, each family can be partitioned, up to a small exceptional fraction, into clusters each agreeing with a single trivariate polynomial. If every box of some fixed positive side fraction also has a fixed positive volume of zeros, each triple of clusters forces its assigned polynomial sum to vanish identically (ordinary root counting gives only $O(bN^2)$ zeros for a nonzero polynomial). Holding two clusters fixed identifies the polynomial in the third direction. The exceptional planes then also vanish by the original per-plane zero density. Thus the entire $F$ vanishes. This use of two-dimensional low-agreement interpolation replaces relative smallness assumptions on individual imaginary planes.

Suppose there are too few expensive array positions in a retained large test box. The real target floors convert cheap real significands to short ordinary rationals. Repeatedly remove an incident coordinate plane if a fraction $1-\epsilon$ of its imaginary magnitudes is at least $2^{-d^8}$ times the current maximum. One dyadic scale suffices for its unmarked entries; all remaining exceptions consume only a small deletion budget. If a side becomes small or the maximum becomes zero, the local arithmetic restriction is contradicted. Otherwise the process stops at a box with imaginary maximum $M>0$ in which the set $S$ of imaginary entries below $2^{-d^8}M$ has a positive fraction of positions in every plane and every fixed-size large subbox, since failure of the latter would allow a single additional scale on that subbox.

Let the exact real reference on this stopped box have orthonormal outer bases $U,V$ and middle slices $U C_y^* V^T$. By the retained conorm and the small residual, the actual mode spaces are graphs with
\[
 Y_y=(U+G)C_y(V+H)^T,\quad
 U^T G=V^T H=0,\quad
 \|G\|+\|H\|\le 5\xi,\quad
 \|C-C^*\|_F\le \xi m_0 ,
\]
where $m_0$ is the lesser retained outer conorm and $\xi=2^{-d^{11}/2}$.
Define
\[
 F_{xyz}=(\Im G_x) C_y^* V_z^T+
          U_x(\Im C_y)V_z^T+
          U_x C_y^*(\Im H_z)^T.
\]
These three arrays are mutually orthogonal by the graph equations and each is polynomial in its other two coordinates with degrees at most $3D$. Expanding the imaginary part of the actual slice gives
$\|\Im Y-F\|_F\le100\xi\|F\|_F$: two-graph terms have a small other graph, while the real core difference has norm at most $\xi m_0$ and every imaginary graph is paid for by its reference conorm. This is a bound relative to the leading imaginary tensor, not relative to the full output, with no lower bound on $M$.

In the plane-polynomial evaluation matrix $W$, individual columns have a common rational denominator with $O(d\log d)$ bits, and its rank on any row restriction is $O(Nd^2)=O(d^6)$. A nonzero maximal minor gives least positive singular value at least $2^{-O(d^7\log d)}$. On $S$, the norm of the restriction of $F$ is at most $2^{-d^8/2}M$. Subtract its minimum-norm solution through the restricted matrix and apply $W$. The change is $o(M)$, giving a nonzero element of the same plane-polynomial space vanishing exactly on $S$, contrary to the agreement principle since $(3D)^3=o(N)$. This proves the density on each large retained test box. Replica balancing and counting good banks give the stated half-retention density on the physical array.

The list and instability transfers use the original packet-local paired eliminations and test batches of linear size. In particular, the deterministic first-factor proof has a fixed-dimensional exceptional space within one hard packet, even for arbitrary fixed $L$. Adjoint decoding preserves norm bounds on every coefficient vector, cannot increase term norms, and preserves ordinary rank budgets; the price and attainment conclusions follow from isometric loss preservation and adjoint contraction. The complete grid, source-parameter and output-transfer proofs, including the local arithmetic test and interpolation lemma, are in the Capstone Proof Collection, Part G.
\end{proof}

\begin{corollary}[Adaptive repair and nonlinear representation on the same family]\label{cor:adaptive-repair}
Fix $c>0$ and a squared relative loss factor $A>1$. On the actual deterministic encoding of Theorem~\ref{thm:full-deterministic-split}, without further mode enlargement, the following hold throughout $r\le J\le r+\lfloor cr\rfloor$ and over both $F=\R,\C$. Work on the hard branch and fix any starting product list with squared loss at most $AE_{J,F}$. The list necessarily has $J$ nonzero terms. Independently multiply each last-factor entry by $1\pm a$ with fair real signs. After seeing the signs, a solver may replace at most $s$ entire last factors and arbitrarily recompute both other factors, keeping the retained vectors up to permutation and nonzero scalar multiples. Let $P_s(a)$ be the probability that such a rank-at-most-$J$ refit of squared loss at most $AE_{J,F}$ exists.

Let $M$ denote the number of last-mode test rows, a fixed positive fraction of the last physical dimension, with $M\ge d^4$. For every $0\le s<J$, uniformly for $2^{-d^2}\le a\le 1/2$,
\[
             P_s(a)=2^{-\Theta(M(J-s))}.
\]
For some $p'>0$ and $b'=\Omega(r)$ the same law holds for $0\le s\le b'/2$ and $2^{-2^{p'r^2}}\le a\le 1/2$. Full replacement succeeds surely. The constants depend only on the fixed source parameters, $c$ and $A$, not on the starting list or signs.

On this same family, consider any successful literal factor list or reconstructed array whose real components (separately real and imaginary over $\C$) are polynomials of degree at most $D\ge1$ in $k$ shared arbitrary real parameters. The formulas may depend on the fit. Charge each rational numerator and denominator in each polynomial coefficient separately, and suppose each has at most $2^{\alpha r^2}$ bits for a sufficiently small fixed $\alpha>0$. Then
\[
 (k+1)\log_2(D+2)=\Omega(r^2)\quad\text{for lists},\qquad
 (k+1)\log_2(r+D+2)=\Omega(r^2)\quad\text{for arrays}.
\]
The exact rational prices, independent attainment, certified common distinguished-subarray border rank, sharp literal-output law, and deterministic either-component density on arbitrary retained halves are those of Theorem~\ref{thm:full-deterministic-split} and are unchanged. The probability bounds concern last-vector multiplicative noise in the specified model, not arbitrary simultaneous changes to every retained factor. The polynomial-description bounds are not a matching parameter-count upper bound in the polynomial-dimensional encoding or a bound for arbitrary circuits.
\end{corollary}

\begin{proof}[Proof mechanism]
Choose a short rational strict squared-loss threshold $R_*>AE_{J,F}$ inside the wide source ceiling. Decode the first two modes by the rational adjoint and selected native pivots, keeping the actual last test entries. By the retained-reference and adjacent-tail estimates of Part G the relative native residual is at most $2^{-d^{35}}$. A Vandermonde minor and the common Cayley denominator bound the test inverse conorm by $2^{O(d^9)}$; normalized replication preserves conorms. The rank-$J$ restricted unfolding is therefore within relative error $\epsilon=2^{-d^8}$ of the reference polynomial-evaluation matrix. Every retained normalized last test vector lies within $2\epsilon$ of its evaluation space, without assuming the fit lies in the exact encoding range.

For degree below $H=O(d)$, interpolation on any $H$ distinct nodes has coefficient-sum bound $K=H(d^4)^{H-1}$. Each normalized test vector has all but $O(H/d^4)$ of its node groups at magnitude at least $1/(4K\sqrt M)$, or interpolation of $H$ small groups contradicts its unit norm. Reveal the signs on $H$ fixed distinct nodes; the pivots predict a successfully retained corrupted vector within $O(\epsilon(1+K))$ at every other test entry. For $a\ge2^{-d^2}$ at most one sign works at each of $\Omega(M)$ large nonpivot entries. Independence multiplies these bounds for $\ell=J-s$ retained vectors; the union over survival choices costs at most $\binom J\ell$. Conversely fix the survivors and require constant signs within each whole last vector: rescaling restores the original list exactly, with probability $2^{-(n_3-1)\ell}$ for full last dimension $n_3=O(M)$. This proves the first law.

For doubly small noise, the retained contraction $PL$ and actual last test unfolding $PZ$ have rank $J$, tame norms and reciprocal-tame conorms. Thus $Z=LC$, where $C=(PL)^\dagger PZ$ has tame norm and reciprocal-tame least row singular value. The pinned Schur comparison makes $L$ within tame times $\lambda\le 2^{-2^{pr^2}}$ of rank $J-b$, $b=\Omega(r)$. Normalize the controlled old rows using their reciprocal-tame norm and the row conorm of $C$; keep arbitrary helper and selector rows exact, paying at most $m+t_0$ directions. The resulting normalized test array is within tame times $\lambda$ of rank at most $J-b'$ with $b'=b-m-t_0=\Omega(r)$. Maximum-volume column and row pivots give coefficient moduli at most one, even over $\C$. Revealing the pivot signs leaves at least $(M-o(M)-J)(b'-s)$ independent predictions on large entries, with survivor and pivot union cost $2^{O(J)}$. For $p'<p$ the prediction width is negligible at the stated amplitude. With $s\le b'/2$ the exponent is again $\Theta(M\ell)$.

For polynomial descriptions homogenize coordinate polynomials with $x_0>0$ on the real unit sphere in $k+1$ variables. For lists, write $U$ for their homogeneous product sum and require $R_*x_0^{6D}-\|x_0^{3D}T-U\|_F^2>0$. The source forces a doubly large term; the homogeneous coordinate bound $2^{L_0}(D+1)^k$, with coefficient length $L_0\le2^{\alpha r^2}$, forces doubly small $x_0$ after accounting for $D$. For arrays fix an invertible square middle contraction at the witness and nonzero outer unfolding minors. Impose their vanishing borders to keep outer ranks. Test every original middle slice after the injective outer restrictions. Commutation, closure of a generated algebra basis of words of length at most $J^2$, and a nondegenerate trace pairing (positive definite over $\R$) certify simultaneous diagonalization of the restricted $B_iA_0^{-1}$. Indeed triangularization makes zero-diagonal elements trace-radical; over $\R$ a nonreal character would give a negative trace of a square. This certifies ordinary rank for every feasible point. The strict tests include the squared modulus of the homogeneous nonzero contraction determinant, bounded by the doubly small source comparison after decoding.

The strict-cell height bound on the positive maximum of the product of tests costs $\Delta^{O(k+1)}(B+1)$ in negative logarithm, for degree $\Delta$ and integer coefficient length $B$ after clearing. Here $\Delta=O(D+1)$ for lists and $\operatorname{poly}(r)(D+1)$ for arrays. Clearing individual coefficients and bounding the other factors costs $\operatorname{poly}(r)(D+2)^{O(k+1)}(L_0+1)$. Comparing with the small $x_0$ or determinant gives
\[
  2^{\Omega(r^2)}\le \operatorname{poly}(r)Q^{O(k+1)}(L_0+1),
  \qquad Q=D+2\ \text{or}\ r+D+2.
\]
Taking logs for small $\alpha$ proves the claim. The construction is unchanged; full test-range, pivot probability and strict-cell rank proofs are in the Capstone Proof Collection, Part H.
\end{proof}

\paragraph{Formal verification status.}
The original three principal computational results retain their theorem numbers and proof scope. The accompanying partial Lean audit map identifies the kernel-checked components and unfinished joins. Theorem~\ref{thm:rational-capstone}, Corollaries~\ref{cor:rational-density}--\ref{cor:erasure-dictionary}, Theorem~\ref{thm:full-deterministic-split}, and Corollary~\ref{cor:adaptive-repair} have distinct mathematical proof and review records, including two targeted internal checks of the main rational-price assembly and the stated randomized distributed precision and deterministic shared-array/first-factor and pinned separate-first-factor extensions, the scoped intrinsic and erasure-robust representation transfers, and the deterministic all-fixed-surplus separate-exponent theorem under its inherited source proof, together with the adaptive repair and nonlinear-description transfer. The new capstone's Lean formalization has not been completed and will be reported in forthcoming work. No human verification is claimed. Linear physical dimensions for the new helper and the separate stronger real-component-only density and common-field derandomization objectives remain open in the stated broader scopes.

\begin{center}
\small
\begin{tabular}{@{}p{.34\linewidth}p{.58\linewidth}@{}}
\toprule
Verification scope & Present record \\
\midrule
Sections 1--11: checked components & The accompanying partial Lean audit map identifies kernel-checked components; no inference of full end-to-end verification. \\
Sections 1--11: unfinished joins & The separate map identifies outstanding source/assembly implications and external theorem boundaries. \\
Section 12 and Parts A--H & Targeted internal mathematical review, including adaptive repair; no completed capstone formalization in Lean. \\
\bottomrule
\end{tabular}
\end{center}


\begin{thebibliography}{99}

\bibitem{hastad} J. H\aa stad, \emph{Tensor rank is NP-complete}, J. Algorithms 11 (1990), 644--654.
\bibitem{hillar} C. Hillar and L.-H. Lim, \emph{Most tensor problems are NP-hard}, J. ACM 60 (2013), Art. 45.
\bibitem{desilva} V. de Silva and L.-H. Lim, \emph{Tensor rank and the ill-posedness of the best low-rank approximation problem}, SIAM J. Matrix Anal. Appl. 30 (2008), 1084--1127.
\bibitem{swz} Z. Song, D. P. Woodruff and P. Zhong, \emph{Relative error tensor low rank approximation}, SODA (2019); ECCC TR18-103.
\bibitem{aam} M. Abrahamsen, A. Adamaszek and T. Miltzow, \emph{The Art Gallery Problem is $\exists\mathbb R$-complete}, J. ACM 69 (2022); arXiv:1704.06969.
\bibitem{shitov} Y. Shitov, \emph{How hard is the tensor rank?}, arXiv:1611.01559.
\bibitem{ss} M. Schaefer and D. \v Stefankovi\v c, \emph{The complexity of tensor rank}, arXiv:1612.04338.
\bibitem{swernofsky} J. Swernofsky, \emph{Tensor rank is hard to approximate}, APPROX/RANDOM (2018), Art. 26.
\bibitem{stade} J. Stade, \emph{Probabilistically checkable proofs for the Existential Theory of the Reals}, arXiv:2605.23517v2 (2 December 2026), recent preprint.
\bibitem{bpr} S. Basu, R. Pollack and M.-F. Roy, \emph{Algorithms in Real Algebraic Geometry}, 2nd ed., Springer, 2006, Theorem 14.16.
\bibitem{dinur} I. Dinur, \emph{The PCP theorem by gap amplification}, J. ACM 54 (2007).
\bibitem{ganzgap} D. Ganz, \emph{Constant-factor hardness of complex tensor border rank}, Hexagon 2612.02657v1 (16 December 2026), unrefereed preprint (related work).
\bibitem{proofcollection} \emph{Technical Proof Supplement to this article}, included in the publication package. Contains the shared calibration, incidence, arithmetic and resource proofs, with a page-indexed proof and dependency guide. Distributed with this article.
\bibitem{capstoneproof} \emph{Capstone Proof Collection}, Parts A--H: exact rational price and ordinary output proof; pinned source, regular-root and quantitative comparison details; full separate-exponent density by adaptive small-kernel completion; deterministic shared-array and first-factor density and pinned separate-component first-factor density; intrinsic arithmetic and numerical transfers; erasure-robust shared-parameter representation and conditional split-component density; deterministic independent-exponent density for arbitrary nearfits throughout any fixed surplus; adaptive repair and nonlinear-description bounds on the same family. Included in the publication package.
\end{thebibliography}
\end{document}